%% file: main.tex
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{inklink}{HTML}{174B70}
\usepackage[colorlinks=true,allcolors=inklink]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\op}{\mathrm{op}}
\newcommand{\fro}{\mathrm F}

\newcommand{\ii}{\mathrm i}
\newcommand{\sgn}{\operatorname{sign}}

\newcommand{\cF}{\mathcal F}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\supp}{supp}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\hypersetup{pdftitle={Learning by features or by examples with a finite memory},pdfauthor={Joshua Nunley},pdfdisplaydoctitle=true}
\title{Learning by features or by examples\\with a finite memory}
\author{Joshua Nunley}
\date{}
\begin{document}
\maketitle

\begin{abstract}
A learner knows the labels of a data matrix and can read the whole matrix repeatedly. How much does the order of the entries matter? With \(d\) examples, proportionally many features and a fixed positive number of bits per feature, one pass by feature beats chance in predicting a random homogeneous halfspace on Gaussian or binary data. Reading the same observations by example gives limiting error one half even with \(o(\log d)\) passes. For \(p\) passes at this rate, the best advantage over chance in example order is of order \(\min\{1,\sqrt{p/\log d}\}\). At any positive limiting storage rate in feature order, even a small positive limiting ratio of passes times memory to \(d\log d\) allows a strict improvement in sign prediction over the error below this scale. When the product of passes and memory is \(o(d\log d)\), we also characterize optimal prediction for finite actions and optimal convex training for norm-bounded linear fits in feature order. These conclusions cover regular Gaussian multi-index models and specified single-index models on binary inputs. The learner can be nonlinear and the final report counts against memory. We also determine the region of fitted empirical distributions at growing bits per feature and give the price of requiring fitted columns to be orthonormal. The proof bounds how much of an additive statistic can survive two-way information flow across successive cuts of the data.
\end{abstract}
\tableofcontents
\input{results}

\input{cuts}

\input{threshold}
\input{cube-edge}

\input{mask}

\input{axis}

\input{price}

\input{fresh}
\input{pressure}
\input{strips}
\input{laws}
\input{training}
\input{construct}
\input{examples}
\input{references}

\end{document}

%% file: results.tex
\section{The experiment and its limits}\label{sec:intro}

Suppose a labeled sample has a hidden unit direction. Its sign on each example gives the label. With all labels in hand, a learner who sees one feature at a time can form each coordinate of the signed empirical mean on the spot. A learner who sees one example at a time has a different problem. Each update contributes to every coordinate of an unfinished sum. Even if the finished answer can be encoded accurately, the partial sums may consume too much memory. Could some other statistic circumvent this obstacle? We answer this question for all measurable state updates, allowing repeated visits to the very same sample.

\subsection{Input and information}

Write \(X\in\R^{n\times d}\) for the design, with columns \(X_j\) the examples, and \(n/d\to\alpha\in(0,\infty)\). Draw an independent uniform orthonormal \(n\times k\) frame \(V\) of fixed width. Given the scores \(G_j=V^\top X_j\), draw the marks \(Y_j\) independently from a known finite channel with probabilities \(p_y(G_j)\). All marks have positive limiting marginal probabilities. We use two designs.
\begin{itemize}
\item The entries are independent standard normals. The channel is the sign of a single score with \(k=1\), or has everywhere positive continuously differentiable probabilities. In the latter case we assume finite Gaussian mean squared likelihood score, valid differentiation under the spherical integrals and Gaussian integration by parts, and that each conditional score density dominates a positive multiple of a centered nondegenerate isotropic Gaussian density. These conditions include fixed positive-slope logistic and probit links, and products of such links on distinct scores.
\item The entries are independent fair signs. Here \(k=1\) and the mark is the noiseless sign or a centered logistic response with fixed positive slope.
\end{itemize}
Write \((G,Y)\) for the reference experiment with \(G\sim N(0,I_k)\) and this channel, also for binary entries. In that case this is a limiting law. The teacher and all scores remain hidden.

The learner knows all the marks before reading \(X\). Each of \(p\) sweeps reads the \(n\) rows, one feature across all \(d\) examples at a time, in the original or reverse order. The choice of orientation may depend on the state at a pass boundary. At each visit the entire current row, position, marks, independent public tape and old state are available. At most \(B\) bits persist between visits and across sweeps, including the final report. All transitions are measurable. No information can be retained by timing, a separate output tape or an uncharged control choice. In example order exactly the same conventions apply to visits to columns. Unless specified otherwise use feature order and require
\begin{equation}\label{product}
          p(B+1)=o(d\log d),\qquad B/n\to r\in[0,\infty].
\end{equation}
Rates for reports are in bits. In proofs we use natural logarithms for entropy unless marked otherwise. There is no bound on running time or the size of a fixed public table.

Define
\[
   \tau(y)=\E[G\mid Y=y],\qquad \Gamma=\E[\tau(Y)\tau(Y)^\top],
        \qquad Q=\Gamma(\alpha I+\Gamma)^{-1}.
\]

\begin{theorem}[Fresh prediction]\label{th:fresh}
Observe any fixed number of new independent examples in full after training. For a bounded loss on finitely many actions depending on their true scores, the limiting optimal expected risk is the least Bayes risk in the following family. Use Borel losses in the Gaussian case and require Gaussian-null discontinuity sets in the binary case. Choose one matrix \(0\preceq H\preceq I\) on the range of \(Q\) with
\[
       -\tfrac12\log_2\det(I-H)\le r,\qquad K=Q^{1/2}H Q^{1/2}.
\]
Omit the price at infinity and extend by zero on the kernel. Independently per new case observe \(m\sim N(0,K)\), with score \(m+(I-K)^{1/2}Z\), \(Z\) an independent standard normal. A single sweep suffices. The converse allows arbitrary postprocessing of the state, marks and all the new inputs.
\end{theorem}

\begin{theorem}[Order and pass cost]\label{th:contrast}
For the noiseless sign on either design the best error on a new sign in feature order tends to
\begin{equation}\label{signrisk}
       \frac1\pi\arccos\sqrt{\frac{(1-2^{-2r})(2/\pi)}{\alpha+2/\pi}} .
\end{equation}
In example order it tends to \(1/2\) under the same product condition. Moreover, for all pass counts and all \(B\ge C_0\log(2d)\), the best advantage over chance in example order satisfies
\begin{equation}\label{eq:critical}
   \frac12-\inf\Prob(\text{error})\ \asymp\
       \sqrt{\min\left\{1,\ \frac Bn,\ \frac{pB}{n\log(2d)}\right\}}.
\end{equation}
The constants, including \(C_0\), depend only on compact bounds for the aspect ratio.

In feature order suppose instead \(B/n\to r\in(0,\infty]\) and
\[
                \liminf\frac{pB}{d\log(2d)}\ge\lambda>0 .
\]
Some learner has limiting upper error at most the value in \eqref{signrisk} minus \(c_{\alpha,r}\min\{1,\lambda\}\), with \(c_{\alpha,r}>0\) independent of \(\lambda\). A strict improvement in limiting upper error is impossible when that lower limit is zero.

Finally, for \(B\ge C d\) and sufficiently small fixed positive improvement over even the infinite-rate value in \eqref{signrisk}, the required order of the pass count is \(1+d\log d/B\) for either presentation. This last assertion concerns the larger product scale. The constants can depend on aspect and improvement.
\end{theorem}

For example, one bit per feature and an equal number of examples and features give strictly positive alignment in one feature scan. Reversing an example scan on its next visit still gives chance with any fixed number of visits. At the transition \(pB\asymp d\log d\), a linear budget buys constant advantage in example order too. Formula~\eqref{eq:critical} separates having room for a final predictor from having room to accumulate its coordinates. To improve in feature order, use the first third of the features to compute scores for a small set of examples, then use these scores to correct the signed mean on the middle third. Releasing the score memory before the last third allows the report to use its full rate. These bounds do not give an exact risk formula for general pass counts at the transition.

\subsection{Training on the sample that produced the report}

For training, the report describes \(W\in\R^{n\times l}\) with fixed \(l\). Evaluate the empirical mean of \(\ell(Y_j,G_j,W^\top X_j)\), where \(\ell\) is nonnegative, continuous, convex in its last argument and of at most quadratic growth. One may add a fixed nonnegative ridge coefficient times \(\|W\|_{\fro}^2\). The score \(G_j\) enters only the evaluation. A sharp value below is a lower bound in probability and on the limiting expected loss, attainable in probability and mean. The best procedures for the different objectives may differ.

Let \(b(y)=e_y/\sqrt{\Prob(Y=y)}\) for standard basis vectors indexed by marks, \(A=\E[G b(Y)^\top]\), \(J=\alpha I+A^\top A\), so \(AA^\top=\Gamma\). All Gaussian noises denoted by \(N\) in the following statements are fresh standard normals of the appropriate dimensions.

\begin{theorem}[Bounded fits]\label{th:ball}
For \(\|W\|_{\fro}\le C\) the sharp value at every rate is the infimum of the population loss, with the corresponding ridge on \(\tr S\), at fitted score
\begin{equation}\label{ball}
       P^\top b(Y)+L^\top(G-A b(Y))+(S-L^\top L)^{1/2}N .
\end{equation}
Use real matrices with
\[
 S\succeq0,\quad \tr S\le C^2,\quad F^\top F\preceq I_l,\quad
 -\tfrac12\log_2\det(I_l-F^\top F)\le r,\quad
 P=J^{1/2}F S^{1/2},\quad L=AJ^{-1}P.
\]
Here \(F\) has one row per mark and the price is omitted at infinity. One sweep suffices.
\end{theorem}

Requiring \(W^\top W=I_l\) changes the problem. It may be useful to put nonnegligible mass on a few features. Call their limiting contribution the \emph{head}. Given \(0\preceq S\preceq I_l\), take \(H\) independent of \((G,Y)\) with covariance \(I_l-S\). Its admissible laws are
\begin{equation}\label{head}
 \begin{cases}
  N(0,I_l-S) &\text{on Gaussian input},\\
  \sum_{i\ge1}a_i\xi_i+D_0^{1/2}Z &\text{on binary input},
 \end{cases}
\end{equation}
where \(a_i\) are deterministic square-summable vectors, \(\xi_i\) are independent fair signs, \(Z\) is independent standard normal and \(D_0\succeq0\). Take a square-integrable displacement \(D\), coupled with \(H,Y\) with \(G\) independent of \((H,D)\) conditional on \(Y\). Require
\begin{equation}\label{budget}
  \alpha L=\E[\tau(Y) D^\top],\qquad
       L^\top L+\alpha^{-1}\E[DD^\top]\preceq S .
\end{equation}
The candidate fitted score is
\begin{equation}\label{scorelaw}
             H+D+L^\top G+(S-L^\top L)^{1/2}N .
\end{equation}

\begin{theorem}[All fitted laws at growing rate]\label{th:laws}
For an orthonormal report, the distance of \(V^\top W\) and the empirical law of \((Y_j,G_j,W^\top X_j)\) to the set of \(L\) and joint laws of \((Y,G)\) and the score in \eqref{scorelaw} specified by \eqref{head}--\eqref{scorelaw} tends to zero in probability. Use Frobenius distance and quadratic Wasserstein distance, embedding the marks by basis vectors. Each fixed member is attainable to any fixed tolerance in one sweep using \(O_\epsilon(d)\) bits, hence asymptotically when \(r=\infty\). If the row norms of \(W\) are required to be at most \(d^{-a}\) for fixed \(0<a<1/2\), use exactly \(S=I_l\).
\end{theorem}

The distance formulation matters. A large fitted value on a vanishing fraction of cases can keep the empirical second moment away from that of every weak limit. At a prescribed finite rate we can nevertheless price convex training exactly.

\begin{theorem}[Orthonormal fits]\label{th:fixed}
At \(0<r<\infty\) with \(W^\top W=I_l\), take the infimum of the population loss at \eqref{scorelaw} with \(D=f(Y,H)\) square integrable. In addition to \eqref{budget}, impose
\begin{equation}\label{price}
 -\tfrac12\log_2\det(I_l-S^{\dagger/2} U S^{\dagger/2})\le r,
 \qquad U=L^\top L+\alpha^{-1}\E[ff^\top].
\end{equation}
The inverse square root is zero on the kernel. A zero determinant costs infinity. The value is a lower bound for all counts in \eqref{product} and sharp for any diverging allowed count. Each fixed tolerance needs only a fixed number of sweeps. Under the row bound of Theorem~\ref{th:laws}, set \(S=I_l\) and one sweep is enough.
\end{theorem}

The pointwise constraint on the Gram matrix prevents dropping an uninformative head for free. Formula~\eqref{price} charges for the dependence of the remaining coefficients on that head. We do not identify all nonconvex training laws at finite rate or the unrestricted orthonormal optimum for every fixed number of passes.

\subsection{Why the access model changes the answer}

Two preprints address one-pass learning on Gaussian data under subquadratic storage. One studies the prediction error for halfspaces with arbitrary updates and binary decisions~\cite{onlinehalf}. The other treats estimation of a direction through a fixed scalar channel~\cite{onlinescalar}. For the noiseless sign we use the theorem on optimal prediction experiments in~\cite{example}, which gives the Gaussian example-order limit as a function of the bit budget, including the regime where \(2B/(n\log_2 n)\) tends to a positive constant in our notation. Having all signs in advance does not change that problem. To see this, draw independent public fair signs \(U_j\). On receiving the labeled example \((X_j,Y_j)\) sequentially, feed \((U_jY_jX_j,U_j)\) to a learner told \(U\) in advance, using separate coins for its tape. Conditional on the teacher, \(Y_jX_j\) is independent of \(Y_j\) by symmetry. The simulated sample therefore has exactly the required law, without storing the actual labels. The reverse simulation just ignores the advance information.

Here we ask for bounds allowing repeated use of the same sample, uniform even when the advantage itself vanishes, including on the cube. As in~\cite{example}, the teacher lives in feature space. Transposing that theorem would put the unknown direction on the examples and supply marks per feature. Here we keep the teacher and marks fixed while changing the presentation. Replacing subsequent visits by new independent samples would also change the experiment.

Wu, Wang and Deng~\cite[Theorem 3.2 and Appendix B]{WWD} separate storage from computation for Gaussian mean estimation and use Gaussian smoothing and grouping. Yang, Grover and Kar~\cite{YGK} study accumulation of distortion for distributed sums, including the limitations of separate tests at single cuts. Related distributed estimation bounds use information inequalities~\cite{BG}. Dagan, Kur and Shamir~\cite{DKS} study linear prediction and approximate perpendicularity in streaming. In a repeated scan the state at a cut may depend on both sides. One could simulate \(p\) visits in one pass by building the transition tables of every segment seen so far for both orientations, composing the reverse tables in the reverse order. Even with the marks available, this simple simulation charges \(O(p(B+1)2^B)\) bits. It misses the regime of linear memory. Section~\ref{sec:cuts} uses two-way separation and the Gaussian information--estimation relation~\cite{GSV} to bound the recoverable part of a sum. Quantization of a known Gaussian statistic has classical precedents, including~\cite{ZL}. We also have to identify which statistic survives the scan.

Empirical projection laws and their algorithmic restrictions appear in Montanari and Zhou~\cite{MZ1,MZ2}, including the optimum over approximate message passing in~\cite[Theorem 3.2]{MZ2}, and in the analysis of Lipschitz algorithms by Huang, Sellke and Sun~\cite{HSS}. Full Gaussian frames, stable projections and adaptive scalar linear measurements are treated in~\cite{gauss,stable,measure}. These resources differ even on a pure noise sample. For a diffuse unit column our region at zero signal forces second moment at least one. With full matrix products one can instead apply \(I-\epsilon XX^\top/d\) to an independent uniform unit vector and normalize. The derivative at zero of its empirical second moment tends to \(-2\alpha\) by the first two sample covariance moments, and the result is diffuse by rotation symmetry. In the other direction, a feature visit can use every entry of a row discontinuously. The two classes therefore need separate analyses.

The Gaussian and binary designs give a common answer for diffuse reports but different head laws. Work on universality and its limitations in high-dimensional classification includes~\cite{Dandi,Mai}. We need estimates uniform over data-selected directions. The proof uses a common random subset of features for testing independence, conditions the remaining rows on small grouped sums and separately bounds what can be encoded in the final report. The added information used in the converse is never charged as a report available to the learner.

%% file: cuts.tex
\section{How much of a sum survives two-way cuts?}\label{sec:cuts}

The same estimate will apply to training and prediction. Work in a fixed environment, allowing a final average over environments. Under a reference \(R\), observations are independent over consecutive blocks \(i\) and columns \(j\le D\le d\). They include centered vectors \(Z_{ij}\in\R^{m_i}\) with
\[
  \E_R e^{u^\top Z_{ij}}\le e^{C\|u\|^2/2},\qquad \sum_i m_i=O(d).
\]
The coordinates within a vector can be dependent. Stack blocks as rows of \(Z\). Use \(O(d)\) blocks. Write \(H_i\) for a discrete record separating the path just after block \(i\), with \(H_0\) at the start. Separation means conditional independence of the left and right paths including their observations and cut records.

\begin{lemma}[Cut variance]\label{cut}
Let a law \(P\) separate at every cut, with log alphabet at most \(b\) per cut, and let \(h\) be its observation-marginal relative entropy from \(R\). Suppose \(b+\E h=o(d\log d)\). Fix coefficients \(a_i\) with total squared norm at most one and \(\max_i\|a_i\|\le d^{-\gamma}\), \(0<\gamma<1/2\) fixed. Fix \(|g_j|\le1\). Write \(S_j=g_j\sum_i a_i^\top Z_{ij}\). At the last cut,
\begin{equation}\label{vc}
       \E\tr\Cov_P(S\mid H_{\rm end})
                  \ge \E\tr\Cov_R S-o(d).
\end{equation}
The coefficients, reference and multipliers can all be chosen in the environment. The bounds are uniform for common deterministic constants and entropy envelopes.
\end{lemma}

\begin{proof}
End a bin of consecutive blocks when its squared coefficient mass first reaches \(1/M\), with \(M=\lfloor d^{2\gamma}\rfloor\). Each bin has mass at most \(2/M\). Keep a possible last partial bin, absorb trailing zeros and pad to \(M\) bins if needed. Retain the cuts at these boundaries. Scale sums by \(\sqrt M\), denote the partial sums by \(S_t\), and extend outside the interval by zero increments and constant endpoint cuts. A sum over \(k\) bins is sub-Gaussian under \(R\) with proxy \(2Ck\) in any unit direction. Use
\[
 \begin{gathered}
 A_t=\E_P[S_t\mid H_t],\qquad V_t=\E_P\|S_t-A_t\|^2,\\
 A=A_t,\qquad A'=A_{t+k},\qquad Y=S_{t+k}-S_t,\qquad
 D_*=\E_P\|A'-A\|^2 .
 \end{gathered}
\]
For this proof unmarked expectations over the path are under \(P\). By separation
\(\E[A+Y\mid H_{t+k}]=A'\) and \(\E[S_t^\top Y]=\E[A^\top Y]\).
Expanding squares gives
\begin{align}
 \E\|Y\|^2-(V_{t+k}-V_t)&=2\E[Y^\top(A'-A)]-D_* ,\label{cutstart}\\
 \E\|\E[Y\mid H_{t+k}]\|^2&\le D_* .\notag
\end{align}

Use \(-M\le t<M\) and \(k=2^j\le\sqrt M\). For sufficiently large constant \(R_0\) set \(W=A'+\sqrt{R_0 k}\,N\) with independent standard Gaussian noise and \(\widehat A=\E[A'\mid W]\), \(m=\E\|\widehat A-A'\|^2\). The pairing of \(Y\) with \(A'-\widehat A\) costs at most \(\sqrt{mD_*}\) by conditioning on the end cut and the noise. Also \(\E\|\widehat A-A\|^2\le 2(m+D_*)\).

Split offsets from \(t\) into disjoint shells \(1,(1,2],(2,4],\ldots\), indexed by \(u=0,1,\ldots\). Let \(\kappa_{tu}\) be the expected divergence of shell data given \(H_t\) from their product reference. By tensorization and the entropy chain rule, \(\sum_u\kappa_{tu}\le h+b\). Conditional on the starting cut the information in \(W\) about all the observations is at most \(D_* /(2R_0 k)\). Indeed include \(A'\) in the input and compare with a normal of mean \(A\) and covariance \(R_0 k I\). Each shell divergence conditioned also on \(W\) increases by at most this quantity. For a centered reference with sub-Gaussian proxy \(\sigma^2\), the squared norm of a changed mean is at most \(2\sigma^2\) times its relative entropy by testing linear forms. Apply this to the shell sums with proxies \(O(2^u)\) and sum the roots to obtain
\[
 \|\E[Y\mid H_t,W]\|_{L^2}\le C_1\sqrt k\,e_{tj}+C_1\sqrt{D_*/R_0},
 \qquad e_{tj}=\sum_{u\le j}2^{-(j-u)/2}\sqrt{\kappa_{tu}} .
\]
Pair with \(\widehat A-A\). Taking \(R_0\) large and using Young's inequality absorbs the terms in \(D_*\) in \eqref{cutstart}. Thus its left side divided by \(k\) is at most \(C_2(e_{tj}^2+m/k)\).

At each origin \(\sum_j e_{tj}^2\le C_3(h+b)\) by the summable geometric kernel. At each destination the same \(A'\) is smoothed at dyadic variances. The Gaussian I--MMSE identity~\cite{GSV} and monotonicity of the error, integrated over disjoint intervals \([s/2,s]\) at \(s=1/(R_0 k)\), give
\[
                     \sum_k m/k\le4R_0 H(A')\le4R_0 b .
\]
The total bound over origins and scales is \(O(M(h+b))\).

For each \(k\), the sum over \(t\) of the variance increments divided by \(k\) is \(V_M\). To bound the interval energies, partition the starts by their residue modulo \(k\) and undo the scaling. Each residue covers every bin once. Under \(R\) the total squared energy is a sum of independent squares over intervals and coordinates with mean \(\tr\Cov_R S\). The individual proxies are at most \(C'k/M\) and sum to \(O(d)\). The centered log moment generating function of the sum is at most \(C'' s^2 d k/M\) for \(|s|\le c M/k\). This follows by integrating the sub-Gaussian tail to bound centered square moments of order \(j\ge2\) by \(j!\) times a constant times the proxy raised to that order, with constants absorbed into the proxy. Hence its shortfall under \(P\) is
\(O(\sqrt{dh k/M}+h k/M)\) by the entropy inequality. Averaged over environments this is \(o(d)\) uniformly for \(k\le\sqrt M\). Restore the scaling, average over residues, divide by \(M\) and average over the order \(\log d\) scales. Since \(V_M/M\) is the terminal residual variance for the original sum, this proves \eqref{vc}.
\end{proof}

\paragraph{Applying the cuts.}
Fix the tape and public marks. For a sweep on independent blocks, record all pass starts, ends, orientations and states crossing a fixed boundary. Padding and explicit control give log alphabet \(O(p(B+1))\). Include the final report \(T\) at every cut. Given this record each side separately verifies its transitions and reconstructs its remaining cuts by scanning from the specified entering states. This proves separation in the product reference. The same proof permits one extra analytical scan of log size \(o(d\log d)\) since the costs of the scans add. Inside a block all transitions may be combined.

Specifying additional cuts and a common report preserves separation. This also holds if the report determines further boundaries and which blocks to disclose in full, since the test at a fixed boundary still separates. For the undisclosed observations the reference is their product law before membership tests. With a common discrete enlargement of log alphabet \(b'\) the average divergence after also revealing the selected block values is at most \(b'\) by disintegrating the product law within each cell, then dropping the divergence of the disclosed marginal.

\begin{corollary}[Changed input law]\label{changed}
Suppose the original sweep is performed under an arbitrary observation law of divergence \(h\) from the product reference and \(\E h=O(d)\). With the same coefficient assumptions as Lemma~\ref{cut},
\[
           \E\|\E[S\mid T]\|^2\le
             C'(\sqrt{d\,\E h}+\E h)+o(d).
\]
Here the environment is included in conditional expectations.
\end{corollary}

\begin{proof}
The changed law need not separate at the cuts. Replace it by the chain having the same initial cut distribution and each changed conditional law of the next block and next cut given the previous cut. The reference path is such a chain by separation. Relative entropy against it cannot increase by the chain rule and convexity. The replacement preserves all triples of consecutive cut, observation and cut, hence the joint law of every block with the common terminal record. The conditional mean of \(S\) given that record is preserved. Apply Lemma~\ref{cut} to the replacement and upper bound its raw second moment by the reference trace plus \(O(\sqrt{dh}+h)\), by the same square moment comparison at unit scale. Subtract and use conditional contraction. This step transfers only first moments.
\end{proof}

%% file: threshold.tex
\section{How quickly the advantage grows in example order}\label{sec:transition}

We now prove the quantitative part of Theorem~\ref{th:contrast}. First suppose both dimensions exceed a sufficiently large constant depending only on the aspect bounds. We treat the remaining sizes at the end of this section. Fix all coins for the converse. In example order a gain much smaller than a constant can be useful. In this section all constants can be chosen uniformly when \(n/d\) stays in a compact subinterval of \((0,\infty)\). We do not impose \eqref{product}. Put
\[
        b=p(B+1), \qquad
        a_*=\min\{1,\ B/n,\ b/(n\log(2d))\}.
\]
We will first bound squared alignment with any direction computed from the record by \(C(a_*+1/n)\), then bound the advantage of an arbitrary classifier by \(C\sqrt{a_*+1/n}\). Two issues arise. The sign likelihood has a singular derivative. Also, on the cube a precise scalar projection usually determines an entire sign column. We resolve the first issue by leaving half the teacher unobserved during differentiation, and the second by a continuous perturbation that changes the experiment with negligible probability.

\subsection{A weighted sum in a restricted memory}\label{sec:weighted}

For \(m\) independent observations, let \(Z_j\) be centered vector functions of the respective observations with sub-Gaussian proxy one in every unit direction. Their coordinates may be dependent. Let \(T\) be the terminal state of a sweep learner. Then
\begin{equation}\label{eq:vcut}
                 \E\|\E[\textstyle\sum_j Z_j\mid T]\|^2
                          \le C mb/\log(2m).
\end{equation}
Ancillary variables may accompany each observation as part of its independent package. We use a common underlying order and its reverse throughout. Unrelated permutations could cross one cut many times per pass. At a cut retain all pass starts, ends, orientations and crossing states at that position. Each side checks the consistency of its own transitions given these data. The record and the observations on either side determine all the crossing states on that side, even when a sweep enters it from the other side. This proves conditional independence of the two paths. The log size of the record is \(O(b)\). We may run the same argument on any subsequence fixed in this environment by fixing all other observations. The omitted stretches are then deterministic maps of the entering states in the specified orientations and can be absorbed into adjoining transitions. The state crossing the new cut still separates the two sides.

Apply the proof of Lemma~\ref{cut} with one bin per observation, increments \(Z_j\) without rescaling and zero divergence. The proxy in a shell of length \(s\) is at most \(s\), so the smoothing and two energy sums are unchanged. In particular the sum over scales and starting positions of the left side of \eqref{cutstart} divided by \(k\) is \(O(mb)\). To see exactly what is being bounded, extend the partial sums and the cuts constantly beyond each end as before. For every \(k=2^j\le\sqrt m\) we have
\[
 \begin{aligned}
 \frac1k\sum_{t=-m}^{m-1}
 \left(\E\|S_{t+k}-S_t\|^2-V_{t+k}+V_t\right)
 &=\sum_{i=1}^m\E\|Z_i\|^2-V_m\\
 &=\E\|\E[S_m\mid H_m]\|^2 .
 \end{aligned}
\]
Each increment occurs \(k\) times and distinct increments are orthogonal in expectation. The variance differences telescope since \(V_0=0\). The right side does not depend on the scale. Divide the summed bound by the number of scales, of order \(\log(2m)\), and project from \(H_m\) to \(T\). This proves \eqref{eq:vcut} without a restriction on \(b\) or the vector dimension. In particular we have not used the independent-coordinate comparison of lower tails from the last part of the cut proof.

Suppose a fixed environment \(\mathcal E\) leaves conditional independence of the observations and a uniform directional sub-Gaussian bound for the centered vectors. It may determine the labels, the weights \(w_j\), and the transitions. If
\(\E w_j^4\le C/d^2\)
for each of \(d\) observations, then
\begin{equation}\label{eq:wcut}
  \E\|\E[\textstyle\sum_j w_j Z_j\mid \mathcal E,T]\|^2
                            \le Cb/\log(2d)
\end{equation}
for conditionally centered \(Z_j\). Indeed, group the nonzero magnitudes in intervals \((2^{i-1},2^i]/\sqrt d\) and write \(m_i\) for their counts. Give the other columns for each estimate, then project back. On \(m_i\ge d^{1/4}\), \eqref{eq:vcut} bounds the expected squared contribution by
\[
      C\frac{b}{\log(2d)}\frac{4^i\E m_i}{d}
              \le C\frac{b}{\log(2d)}\min(4^i,4^{-i}).
\]
On \(m_i<d^{1/4}\) the bound is \(Cb\min(d^{-3/4}4^i,4^{-i})\), using just a constant for the denominator logarithm. Sum the square roots by Minkowski. In the second sum the factor after removing \(\sqrt b\) is \(O(d^{-3/16})\).

\subsection{Differentiating a sign likelihood}\label{sec:flux}

Represent the teacher by a standard normal vector \((u,z)\) divided by its length. The two blocks differ in size by at most one. Write \(x_j=(a_j,b_j)\) for example \(j\), use \(R_0=\|u\|\), \(\theta=u/R_0\), and set
\[
               s_j=(a_j^\top u+b_j^\top z+e_j)/\sqrt n .
\]
In the Gaussian case \(e_j=0\). On the cube take independent \(e_j=\sqrt n\,d^{-6}N_j\) with standard normal \(N_j\). For the proof use training labels \(Y_j=\sgn s_j\). On the cube the probability that any label changes is \(O(d^{-5})\), since the unperturbed numerator conditional on any column is \(N(0,n)\). The new example is always unperturbed.

At fixed \(u\), design and perturbations integrate out \(z\) under its standard normal law \(\gamma\). Write \(p_y\) for the probability of a given label pattern. Then
\begin{align}
    \nabla_u p_y&=\sum_j a_j y_j L_{jy},\notag\\
    L_{jy}&=\int \delta_0(\sqrt n\,s_j)
               \prod_{i\ne j}1_{\{y_i s_i>0\}}\,d\gamma(z).\label{eq:facet}
\end{align}
Here the delta denotes surface integration with Gaussian density divided by \(\|b_j\|\). For either design we can restrict attention to the event that the matrix of \(b\)-columns has operator norm at most \(C\sqrt n\), and every submatrix on at most \(2\eta n+1\) columns has least singular value at least \(c\sqrt n\), for small enough fixed \(\eta>0\). Failure has probability exponentially small in \(n\). For each fixed unit vector on a prescribed support, sums of squares of independent variance-one sub-Gaussian row pairings have exponential tails for fixed relative error. Apply a fixed-mesh sphere net on each small support and a union bound, first choosing the global operator bound by nets and then choosing the support fraction sufficiently small. On this event two facets intersect only on a surface-null set. Differentiating one offset at a time gives \eqref{eq:facet}. The probability is Lipschitz in the offsets on this event.

\begin{lemma}\label{lemma:flux}
Let \(\mathcal G\) denote the design event above. On \(\mathcal G\) the facet weight splits into nonnegative \(L_{jy}^g+L_{jy}^b\) measurable given the \(b\)-columns, the offsets \(a_i^\top u+e_i\) and the pattern. With \(w_j=y_j L^g_{jy}/p_y\) at the realized labels, zero at zero mass or on design failure,
\[
 \E[1_{\mathcal G}|w_j|^4]\le C/n^2,\qquad
   \E\left[1_{\mathcal G}\sum_y R_0\|a_j\|L^b_{jy}\right]\le Ce^{-cn}.
\]
\end{lemma}

\begin{proof}
Fix \(j\). Let \(B_-\) collect the other \(b\)-columns. Construct a matrix field \(D\) independent of \(b_j\) before observing the labels, setting it to zero if the same design tests on \(B_-\) alone fail. Its purpose is to probe facet \(j\) without paying for the other facets.

Let \(N=\sum_{i\ne j}\phi(s_i)\) for a smooth function in \([0,1]\) equal to one on \([-h,h]\) and zero outside \([-2h,2h]\). Take \(h>0\) small and use \(\chi=\chi_0(N/n)\) for a smooth cutoff equal to one below \(\eta/2\) and zero from \(\eta\) onward. Take \(c(s)\ge0\) equal to \(s^{-2}\) near zero and smoothly cut off outside \((-h,h)\). Set
\[
 R=\left(I+\frac1n\sum_{i\ne j}c(s_i)b_i b_i^\top\right)^{-1},
                   \qquad D=\chi R ,
\]
using \(D=0\) where the cutoff vanishes. On its support the active subset has at most \(\eta n\) columns. Locally include the potentially active columns \(H_i=b_i/\sqrt n\) in \(H\), writing \(C_1=\diag(c(s_i))\). This is possible even on the boundary of the cutoff, since \(\phi=1\) on the closure of the support of \(c\). Set \(\Delta_{ii}=1/(1+c(s_i))\), smoothly extended by zero at zero margin. Use the identity
\[
                  R=I-H[\Delta+(I-\Delta)H^\top H]^{-1}(I-\Delta)H^\top .
\]
The bracket remains invertible even at simultaneous zeros. In the homogeneous system first eliminate the coordinates with \(\Delta_{ii}=1\), then divide the remaining equations by \(1-\Delta_{ii}\). The resulting matrix is a positive definite principal Gram matrix plus a nonnegative diagonal. This proves smooth extension. In particular \(D b_i=0\) on every other facet, including where the cutoff vanishes. Where the active margins are nonzero,
\[
       RH(I+C_1)=RH+(I-R)H(H^\top H)^{-1}
\]
has uniformly bounded norm, since \(I-R=RH C_1 H^\top\). It follows that \(\|Rb_i\|\le C\sqrt n/(1+c(s_i))\).

These estimates give \(\|\operatorname{div}D\|\le C\sqrt n\) in the \(z\) variables. Indeed the gradient of \(\chi\) has norm at most \(C\|B_-\|_{\op}\sqrt d/(n\sqrt n)\). The divergence of \(R\) is the sum of
\[
      -\frac{c'(s_i)}{\sqrt n}\left(\frac{b_i^\top R b_i}{n}\right) Rb_i .
\]
Factor out \(RH(I+C_1)\). The remaining coefficients are bounded since \(|c'|/(1+c)^2\) is bounded.

Integrate the vector field \(D b_j/n\) by parts under \(\gamma\) on the label polyhedron. Only facet \(j\) contributes. Its integral in \eqref{eq:facet} with extra weight \(b_j^\top D b_j/n\) equals
\[
           y_j\,\E_z\left[1_{\{Y=y\}}\,
                     b_j^\top(Dz-\operatorname{div}D)/n\right].
\]
Where \(\chi=1\) the weight is bounded below by a positive constant. Indeed \(R\) is the identity off the active span, and the design test including \(j\) bounds the squared distance of \(b_j\) from that span below by \(cn\). Take \(L^g\) to be the integral on \(\chi=1\). Nonnegativity of the weight and conditional Jensen at the realized pattern give, for \(k=2,4\),
\[
 \E[1_{\mathcal G}|w_j|^k]\le
 C\,\E\left[1_{\mathcal G}
 \left|b_j^\top(Dz-\operatorname{div}D)/n\right|^k\right].
\]
Remove the full design indicator on the right by nonnegativity. Then \(b_j\) is independent of \(Dz-\operatorname{div}D\), whose norm is at most \(\|z\|+C\sqrt n\). The directional fourth moments of \(b_j\) are bounded, proving the claimed moment estimate.

The remaining integral requires at least \(\eta n/2\) other small margins. Summation over patterns costs a factor two on facet \(j\). Fix the design and integrate over the Gaussian teacher and any perturbations. For each subset of \(\lfloor\eta n/2\rfloor\) other margins together with \(j\), the covariance of these normalized scores dominates a constant times identity by the design test. Their joint density bound, setting \(s_j=0\), gives an upper bound \(C(Ch)^{\lfloor\eta n/2\rfloor}/\sqrt n\) for the unnormalized delta with the small margins imposed. Choose \(h\) small enough to beat the subset count. On the design event the density of the unnormalized \(j\)th score is at most \(C/\sqrt n\), and the Gaussian conditional second moment of \(R_0\) on this surface is at most \(n\). Cauchy--Schwarz absorbs that factor. The remaining \(\|a_j\|\) has polynomial moments in the design average. This proves the lemma.
\end{proof}

\subsection{Pricing the score}

Let \(P_\theta=I-\theta\theta^\top\) and \(S=\sum_j w_j P_\theta a_j\). For the analysis only, condition on
\[
          \mathcal E=(u,(b_j,a_j^\top u+e_j)_j,Y,\text{coins}).
\]
We do not condition separately on \(e_j\). Write \(q_j=(a_j^\top u+e_j)/R_0\). At fixed \(u\), \(b\)-columns and \(q\), the pairs \((a_j,e_j)\) have the product of their individual slice laws. The conditional likelihood of \(y\) at any point on these slices is
\[
               \Prob_z\{y_j(R_0q_j+b_j^\top z)>0\text{ for all }j\}.
\]
It is constant across the remaining slice variables, so disclosing the pattern preserves this product. Separating the noise from the projection here would reveal too much on the cube. The weights are determined by this information. In the Gaussian case the tangential inputs \(P_\theta a_j\) are independent standard normals on the tangent space. Thus \eqref{eq:wcut} gives
\begin{equation}\label{eq:gain-score}
                \E\|\E[S\mid\mathcal E,T]\|^2\le C b/\log(2d).
\end{equation}
On the cube Lemma~\ref{lemma:slice} below gives the same estimate up to \(o(1)\) with the indicator of typical environments and \(\sqrt n/3\le R_0\le 2\sqrt n\) inside the outer expectation. Indeed the centered slices are uniformly directionally sub-Gaussian there. The added conditional means have total expected squared norm at most
\[
                 C(1+\log d)^C d^{-2}\ d\sum_j \E w_j^2=o(1).
\]

Let \(t\) be any unit vector in the first block chosen using the final state, labels and coins. Put \(a=\E[(t^\top\theta)^2]\) and let \(m\) be the block dimension. On the unit sphere the harmonic
\(F(\theta)=(t^\top\theta)^2-1/m\)
has Laplacian eigenvalue \(-2m\) and gradient norm at most \(2|t^\top\theta|\). Integrate by parts against \(p_y\) at fixed radius, design, perturbations, label pattern and coins. The learner and \(t\) are then constant. Restrict to the design event and the above radius interval, which are independent of the angle, at exponentially small cost on the left. By \eqref{eq:facet} and Lemma~\ref{lemma:flux}, the right side uses just the gradient paired with \(R_0 S\), up to exponentially small error. For the cube discard the exceptional environments of Lemma~\ref{lemma:slice} \emph{after} integration by parts. This costs \(o(1)\) since their probability is \(O(d^{-12})\) and, on the radius interval, \(\E[R_0^2\|S\|^2 1_{\rm interval}]\le C n^3\) by the weight bound. We do not differentiate the exceptional set. All remaining factors paired with \(S\) are known given \(\mathcal E,T\). By \eqref{eq:gain-score} and Cauchy--Schwarz,
\[
          2m(a-1/m)\le C\sqrt n\sqrt a
                 \left(1+\sqrt{b/\log(2d)}\right)+O(1).
\]
The other block has the same bound. On the cube the second calculation may use its own smoothing and conditioning. Return to the true labels by the coupling, applied to each fixed estimation rule. Its squared alignment lies in \([0,1]\), so this costs \(O(d^{-5})\) uniformly. There is no need to couple two posterior laws at a fixed report. Normalizing each part of any unit vector \(t\) selected in the full space and using a fixed default at zero gives
\[
                     \E[(t^\top v)^2]\le C(1+b/\log(2d))/n.
\]
The labels alone are independent of the teacher by column symmetry. Hence a spherical cap bound over at most \(2^B\) possible vectors at fixed labels and coins also bounds the expectation by \(C(B+1)/n\). This proves the alignment bound.

Let \(J\) include all prediction information before seeing the fresh example. Apply the bound to the top eigenvector of \(M=\E[vv^\top\mid J]\). For two independent posterior copies \(v,v'\), write \(q=v^\top v'\). Then
\[
          \E q^2=\E\tr M^2\le\E\|M\|_{\op},\qquad
          \E q=\E\|\E[v\mid J]\|^2\le\E\|M\|_{\op}.
\]
The mean squared posterior sign expectation given \(J\) and the entire fresh example equals the expected product of the replicas' fresh signs. For Gaussian input this product in expectation is \((2/\pi)\E\arcsin q\) by rotation. On the cube Lemma~\ref{lemma:resonance} gives the formula up to \(O(1/d)\) at \(|q|\le 1/2\) for typical individual directions. Both are marginally uniform. Charge larger correlations to \(4\E q^2\). Since \(|\arcsin q-q|\le Cq^2\), the squared posterior expectation averages at most \(C(a_*+1/n)\) in both designs. This proves the desired upper bound by Cauchy--Schwarz.

\subsection{The matching procedure}\label{sec:match-example}

Assume \(B\ge C_0\log(2d)\) and set
\[
       m_0=\left\lfloor c_1\min\{n,B,pB/\log(2d)\}\right\rfloor .
\]
First take \(C_1\) large enough to reserve half the memory for finished signs and bookkeeping. Choose \(c_1\) small compared with \(1/C_1\), then \(C_0\) and the dimension threshold sufficiently large that flooring loses at most a factor two in \(m_0\) and the group capacity. Store only the signs \(\widehat s_i\) of the totals \(\sum_j x_{ij}Y_j\) for the first \(m_0\) coordinates. Compute groups of at most \(\lfloor B/(C_1\log(2d))\rfloor\) totals, one group per pass, with space for the finished signs. Use integers on the cube and mesh \(d^{-5}\) within polynomial ranges on Gaussian data, with a default on overflow. Use fair tie breaking. A group index and a finished flag cost \(O(\log(2d))\) bits even when \(p\) is huge, since at most \(n\) groups are used and further sweeps preserve the answer. Predict by the sign of the sum of the corresponding fresh coordinates multiplied by \(\widehat s_i\).

On Gaussian inputs and conditional on \(v\), the \(i\)th true total has the distribution
\[
              v_i\sum_{j=1}^d |G_j|+\sqrt{1-v_i^2}\sqrt d\,Z
\]
for independent standard normals. Rounding changes its sign with probability \(O(d^{-4})\) for \(|v_i|\le1/2\) by the density bound and tails. Larger coordinates are exponentially rare. The conditional expected agreement of the true sign with \(\sgn v_i\), measured as the product of signs, is nonnegative and bounded below by a positive constant on \(1\le\sqrt n|v_i|\le2\), an event of probability bounded below. Thus the expected inner product of the normalized sign vector with \(v\) is at least \(c\sqrt{m_0/n}\). Its second moment is at most \(m_0/n\) by support. The Gaussian arcsine formula and small enough \(c_1\) give the matching advantage.

On the cube the conditional mean of a signed input \(x_iY\) has the sign of \(v_i\) and magnitude
\[
            \Prob\left(\left|\textstyle\sum_{j\ne i}v_j x_j\right|<|v_i|
                              \,\middle|\,v\right)
\]
almost surely. By the scalar estimate in Section~\ref{sec:cubedge} this is at least \(c/\sqrt n\) on \(1\le\sqrt n|v_i|\le2\) for a typical teacher. A binomial comparison gives the same conditional agreement bound as above. Given the first \(m_0\) fresh coordinates the expected teacher label differs from
\(\sqrt{2/\pi}\,\sigma^{-1}\sum_{i\le m_0}v_i x_i\),
where \(\sigma\) is the norm on the remaining coordinates, by at most
\(C/d+C|\sum_{i\le m_0}v_i x_i|^3\).
Indeed with all but \(O(d^{-12})\) probability \(\sigma>1/2\) and the remaining normalized teacher satisfies the same scalar estimate. The mean cubic error is \(O((m_0/n)^{3/2})\) by the sign fourth moment and the spherical mass moments. The predicted sign pairs with fresh \(x_i\) in expectation over the fresh data at
\[
            \widehat s_i\,\E|\textstyle\sum_{j\le m_0}x_j|/m_0 ,
\]
of order \(1/\sqrt{m_0}\) in absolute value. Averaging over training given the teacher gives a leading term at least \(c\sqrt{m_0/n}\). This proves the lower bound in the second design as well.

\paragraph{The remaining dimensions.}
The aspect bounds make \(n\) bounded whenever either dimension falls below the threshold. Store the single bit \(Y_1\sgn x_{11}\) and multiply it by the fresh first-coordinate sign. If \(h_i(v)=\E[Y\sgn x_i\mid v]\), independence of the two examples gives advantage \(\E h_1(v)^2/2\). For Gaussian inputs \(h_1(v)=(2/\pi)\arcsin v_1\), so the advantage is at least \(2/(\pi^2 n)\). For fair signs,
\[
    v^\top h(v)=\E[|v^\top x|\mid v]\ge1/\sqrt3
\]
by interpolation between the second and fourth moments, since the latter is at most three. Exchangeability gives advantage at least \(1/(6n)\). These bounds suffice on the bounded range. The upper bound there is trivial since the right side of \eqref{eq:critical} is bounded below by a positive constant for \(B\ge C_0\log(2d)\).

%% file: cube-edge.tex
\section{A noisy slice and two fresh projections on the cube}\label{sec:cubedge}

Here we prove the two estimates used in the example-order argument. The first concerns a teacher projection observed by the proof to polynomial precision. The second concerns two teacher directions that may have arbitrary dependence.

\subsection{Typical individual directions}

In dimension proportional to \(d\), put
\(\mathcal D(q)=\operatorname{dist}(q,\pi\mathbb Z^m)\).
Except with probability \(O(d^{-12})\), a uniform direction \(t\) has
\begin{equation}\label{eq:dio}
 \begin{gathered}
  \|t\|_\infty\le C\sqrt{\log d/d},\qquad \sum_i t_i^4\le C/d,\\
  \mathcal D(st)\ge c\min(|s|,\sqrt d)\qquad (|s|\le d^{30}).
 \end{gathered}
\end{equation}
Any subset of at most \(\eta_0d\) coordinates holds at most \(1/100\) of the squared mass for small fixed \(\eta_0\). All bounds allow any prescribed fixed polynomial failure exponent. Indeed write \(t=g/\|g\|\) for independent standard normals. Norm, maximum and subset bounds follow by Gaussian tails and a subset union. For fourth moments truncate at \(C\sqrt{\log d}\) and apply the bounded-sum exponential inequality. For \(|s|\le c_1\sqrt d\), the coordinates with \(|g_i|\in[1/2,1]\) carry a fixed positive mass, giving the distance estimate. For higher frequencies \(w=s/\|g\|\) is bounded away from zero. The mean \(\E\sin^2(wg_i)=(1-e^{-2w^2})/2\) is bounded below. Concentration on a polynomial grid up to \(d^{31}\), followed by the Lipschitz bound \(2\|g\|/\sqrt m\) for the empirical mean, gives the result. The same distance bound, up to a change of constant, holds simultaneously after dropping any fixed power of \(\log d\) entries. Indeed deleting \(I\) decreases \(\mathcal D(st)^2\) by at most
\[
       \min\left\{s^2\sum_{i\in I}t_i^2,\ \pi^2|I|/4\right\}
             =o(\min\{s^2,d\})
\]
for nonzero \(s\), by the maximum-coordinate bound.

For such \(t\), the distribution function of \(t^\top x\) for independent signs \(x\) differs uniformly from the standard normal one by \(O(1/d)\). Indeed for \(|s|\le d^{1/10}\)
\[
  \left|\prod_i\cos(st_i)-e^{-s^2/2}\right|
         \le C(s^4/d)e^{-s^2/2}
\]
by expanding the log cosine. At larger frequencies use
\(\left|\prod_i\cos(st_i)\right|\le\exp(-c\mathcal D(st)^2)\).
The Fourier smoothing inequality with cutoff \(d^3\) gives the claimed bound by integration of the absolute difference divided by frequency. This estimate also holds with high probability on any prescribed proportional complement after normalization and simultaneously on the one-coordinate deletions, by applying the same bounds with a larger polynomial exponent.

\subsection{Conditioning at polynomial resolution}

\begin{lemma}\label{lemma:slice}
Let \(t\) satisfy the above typicality properties,
\(q=t^\top x+\sigma N\) with \(N\) an independent standard normal and \(d^{-7}\le\sigma\le d^{-5}\). For \(|s|\le C_0\sqrt{\log d}\),
\[
    \|(I-tt^\top)\E[x\mid q=s]\|\le C(1+\log d)^C/d
\]
and \(x-\E[x\mid q=s]\) is uniformly directionally sub-Gaussian under the conditional law.
\end{lemma}

\begin{proof}
Tilt by \(e^{sq}\), leaving the slice unchanged. The independent signs now have means \(\mu_i=\tanh(st_i)\), and the independent normal has mean \(\sigma s\). The density of \(q\) at \(s\) in the tilted law is bounded below uniformly. Its mean differs from \(s\) by \(O((1+|s|)^3/d)\), its variance tends uniformly to one, and Fourier inversion gives convergence of the centered density there to \(1/\sqrt{2\pi}\). In detail, on bounded frequency intervals expand the centered independent factors using the vanishing maximal coefficient. Up to \(d^{10}\) the product is bounded by \(\exp[-c\min(w^2,d)]\) by \eqref{eq:dio} and
\[
    |\cos(wt_i)+\ii\mu_i\sin(wt_i)|^2
              =1-(1-\mu_i^2)\sin^2(wt_i).
\]
Beyond \(d^{10}\) the smoothing factor \(e^{-\sigma^2w^2/2}\) suffices.

For a further tilt by \(e^{z^\top x}\) with \(\|z\|\le C_1\sqrt{\log d}\), the density is still bounded above uniformly. Omit the \(O(\log d)\) indices with \(|z_i|>1\) in the modulus estimate. For larger \(\|z\|\) use the crude bound \(C/\sigma\le\exp(C\|z\|^2)\). If \(f_{s,z}\) is the density after both tilts and \(\E_s\) denotes expectation under the first, change of measure gives
\[
  \E[e^{z^\top(x-\mu)}\mid q=s]
       =\E_s[e^{z^\top(x-\mu)}]\frac{f_{s,z}(s)}{f_{s,0}(s)}
       \le C\exp(C\|z\|^2),
\]
using Hoeffding's bound for the independent tilted signs. The resulting Gaussian tails give the centered sub-Gaussian bound.

Finally \(\|(I-tt^\top)\mu\|\le C|s|^3(\sum_i t_i^6)^{1/2}\).
The multiplier in coordinate \(i\) for the Fourier inversion of the density weighted by \(x-\mu\) is
\[
           \frac{\ii(1-\mu_i^2)\sin(wt_i)}
                    {\cos(wt_i)+\ii\mu_i\sin(wt_i)} .
\]
For \(|w|\le d^{1/10}\) this is \(\ii wt_i\) with error at most
\(C(|w|s^2+w^2|s|+|w|^3)|t_i|^3\).
Projection kills the leading term. The error integrates in Euclidean norm against the modulus bound to \(O((1+\log d)^C/d)\). For larger frequencies bound each numerator by the product with the corresponding factor omitted, absorbing \(\sqrt m\) in the tail. Divide by the density to finish.
\end{proof}

In Section~\ref{sec:flux} use \(t=\theta\) and divide the noisy offsets by \(R_0\). On the indicated radius interval the smoothing standard deviation lies in the required range. A union bound using the sign moment generating function makes the probability that some slice value exceeds the indicated range \(O(d^{-12})\) for \(C_0\) sufficiently large.

\subsection{An estimate for a dependent pair of directions}

\begin{lemma}\label{lemma:resonance}
Let \(t,u\) be individually typical in the sense of \eqref{eq:dio} and its small-subset condition, with \(|t^\top u|\le1/2\). On a fresh sign column \(x\),
\[
     \left|\E_x[\sgn(t^\top x)\sgn(u^\top x)]
                -\frac2\pi\arcsin(t^\top u)\right|\le C/d .
\]
\end{lemma}

\begin{proof}
No simultaneous typicality of their linear combinations is assumed. Smooth each sign by independent normal noise of standard deviation \(d^{-4}\). The change in expectation is \(O(1/d)\) by the scalar estimate at distances \(d^{-3}\), and smaller for the Gaussian comparison. Use the identity for a smoothed sign at \(x\)
\[
             \frac2\pi\int_0^\infty e^{-d^{-8}s^2/2}\sin(sx)\,\frac{ds}{s},
\]
verified by differentiation at fixed \(d\) and the value at zero. Restrict both frequencies to \([d^{-6},d^7]\) at cost \(o(1/d)\) by the first absolute moment and the smoothing factor. The other truncated absolute integral costs \(O(\log d)\). For the regions with both frequencies outside, use \(|\sin(sx)|\le s|x|\) at the lower ends and Cauchy--Schwarz. Products of sines give differences of cosines at \(s t\pm w u\).

Below \(d^{1/10}\) in both frequencies, let
\[
       \Delta(s,w)=\prod_i\cos(s t_i+w u_i)-e^{-\|s t+w u\|^2/2}.
\]
Allow signed arguments. This difference and its derivatives through order one in each argument have absolute value at most
\(C d^{-1}(1+|s|+|w|)^C e^{-c(s^2+w^2)}\).
Indeed the remainder in the log cosine after the quadratic has derivatives bounded by \(C|z|^3,Cz^2\). Use the fourth-power sums, H\"older, the vanishing maximum argument and the lower Gram bound. The difference \(\Delta(s,w)-\Delta(s,-w)\) vanishes on each axis. Integrating the derivative bounds along any coordinate below one, using the mixed derivative when both are small, makes the integral against \(ds\,dw/(sw)\) of order \(1/d\).

Above this first box the Gaussian term is negligible. Bound the other modulus by \(\exp[-c\mathcal D(st\pm wu)^2]\). For \(|s|,|w|\le c_2\sqrt d\) we have
\begin{equation}\label{eq:unwrapped}
                \mathcal D(st\pm wu)\ge c_3\sqrt{s^2+w^2}.
\end{equation}
Discard coordinates where either vector has magnitude \(>C_2/\sqrt d\), of which there are at most \(2d/C_2^2\). Choose \(C_2\) large enough for the small-subset condition, then \(c_2\) small enough to prevent wrapping on the remaining coordinates. Their restricted Gram still has smallest eigenvalue bounded below. If the larger frequency exceeds \(c_2\sqrt d\) while the smaller is below a sufficiently small \(c_4\sqrt d\), use \eqref{eq:dio} and the triangle inequality. Both regions give negligible tails.

Consider the remaining dyadic boxes \(s\in[S,2S], w\in[W,2W]\) with \(S,W\ge c_4\sqrt d/2\). For \(1\le R\le c_5\sqrt d\) the area with \(\mathcal D(st\pm wu)\le R\) in such a box is at most
\[
                   C R^2(1+\min(S,W)/\sqrt d).
\]
Indeed if \(W\) is smaller, divide its interval into strips of width \(c_6\sqrt d\). For any two points of the set in a strip,
\(\mathcal D((s-s')t)\le 2R+c_6\sqrt d\).
By \eqref{eq:dio} choose \(c_5,c_6\) small enough to force \(|s-s'|\le c_2\sqrt d\). Then \eqref{eq:unwrapped} on the difference forces both differences to be \(O(R)\). This proves the area bound. Interchange coordinates when \(S\) is smaller. Integrate the modulus in unit shells of \(R\), using trivial area beyond \(c_5\sqrt d\). The total is at most
\[
            C\sum_{S,W}\frac{1+\min(S,W)/\sqrt d}{SW}+o(1/d)=O(1/d).
\]
Indeed, setting \(S,W\) to constant multiples of \(2^i\sqrt d,2^j\sqrt d\) leaves the summable terms \(2^{-i-j}+2^{-\max(i,j)}\) after factoring out \(1/d\). This proves the lemma.
\end{proof}

%% file: mask.tex
\section{A common random subset of features}\label{sec:mask}

For the proofs we can disclose the teacher and independent auxiliary randomness to the analyst. Let \(T\) be the report of a feature scan as in Section~\ref{sec:cuts}. Take a fixed-width matrix \(U\) selected using \(V,T\), the marks, the tape and this auxiliary randomness. Suppose \(\|U\|_{\fro}\) is bounded and \(V^\top U=0\). The following result also allows the analyst to know all columns of marks other than the one being tested. More precisely, for a test on a fixed mark \(y\), one may reveal the entire input columns \(X_j\) for \(Y_j\ne y\). The sweep still has its original access rights.

\begin{lemma}[Centered tests]\label{centered}
Suppose the probability \(p_y\) of the tested mark is continuous and positive on a connected open set \(O_y\) with Gaussian-null boundary and zero elsewhere up to null boundaries. For \(h\in C_c^\infty(O_y)\) and a score coordinate \(l\), put
\[
    f(g,Y)=\mathbf 1_{\{Y=y\}}\,(g_l h(g)-\partial_l h(g))/p_y(g),
\]
extended by zero outside the support. For every smooth compactly supported \(\phi\),
\begin{equation}\label{mask}
             \E\left|\frac1d\sum_j f(G_j,Y_j)\phi(U^\top X_j)\right|\to0.
\end{equation}
This also holds for a linear \(\phi\).
\end{lemma}

\begin{proof}
We first prove the assertion for compact support. Use a single random subset \(I\) of the features, each included independently with probability \(\delta>0\). Write \(O\) for its complement. Call it good if \(\|V_I^\top V_I\|_{\op}\le2\delta\), which holds with probability tending to one since \(k\) is fixed and \(\sum_i\|V_{i,\cdot}\|^4=o_P(1)\). In a column write \(g=g_O+g_I\) for the two score components. Take compact sets \(J_0\subset\operatorname{int}J\subset J\subset O_y\) with \(\supp h\subset J_0\) and \(0<c<\min_J p_y\). Split off a flag within mark \(y\) with joint density relative to the unmarked product input
\[
             c\mathbf 1_{\{I\ {\rm good},\ g_O\in J_0,\ g\in J\}}.
\]
Split independently across examples given \(V,I\). This preserves the original law after forgetting flags. In particular \(I\) is independent of all original data, \(U\) and the sign of the tested sum in \eqref{mask}.

We may replace \(f\) in the signed expectation by
\(\mathbf 1_{\rm flag}\, h(g_O)(g_I)_l/(c\delta)\)
at a cost tending to zero in the order dimension first, then \(\delta\downarrow0\). To verify this, condition on the original sample and \(V\). On the tested mark the flag gives a factor \(\mathbf 1_{\{g\in J\}}/p_y(g)\) after cancellation. The mask sum \(g_I\) has conditional mean \(\delta g\) and covariance
\(\delta(1-\delta)\sum_i V_{i,\cdot}^\top V_{i,\cdot} X_{ij}^2\).
The sum tends to \(I_k\) in probability by Haar fourth moments, and \(\max_i\|V_{i,\cdot}\||X_{ij}|\to0\). These statements are under the original unmarked law and suffice for the bounded marked test. At fixed \(\delta\), the conditional triangular array central limit theorem applies uniformly for the bounded shifts \(g\in J\) by compactness. The integrand \(h(g-g_I)(g_I)_l\) there is bounded. Omitting bad masks costs \(o(1)\). Gaussian integration by parts gives the limiting expression before the mark factor as
\[
   g_l\,\E h((1-\delta)g-\sqrt{\delta(1-\delta)}N)
   -(1-\delta)\E\partial_l h((1-\delta)g-\sqrt{\delta(1-\delta)}N).
\]
It tends uniformly on \(J\) to the stated numerator. The same argument with the original sign bit and fitted test left fixed is valid because they are mask-independent. Mean absolute error per column suffices, with no independence of masks across columns.

Expand \(\phi\) around \(U_O^\top X_{O,j}\) through its linear term in \(U_I^\top X_{I,j}\). The absolute remainder is bounded by \(C\|U_I^\top X_{I,j}\|^{3/2}\) by combining first- and second-order bounds. In the original law \(\E|(g_I)_l|^4=O(\delta^2+\delta/n)\) by conditioning on \(V,I\). The expected empirical second moment of \(U_I^\top X_{I,j}\) is \(O(\delta)\), since we can bound it by \(\|X\|_{\op}^2\|U_I\|_{\fro}^2/d\) and average the coefficient mass over the mask. Here and below \(\|X\|_{\op}/\sqrt d\) has bounded moments of every fixed order on both designs by scalar sub-Gaussian tails on sphere nets. Dropping the flag in the absolute bound and using H\"older gives a total normalized error \(O(\delta^{1/4})+o(1)\) at fixed \(\delta\), including the multiplier \(1/\delta\).

Reveal \(V,I\), tape, marks, flags, unflagged columns and all outside rows. For each flag the remaining column on \(I\) is product input conditioned on \(g_I+g_O\in J\). By the positive distance of \(J_0\) from the exterior of \(J\), the divergence of the remaining data from product input is at most \(C d e^{-a/\delta}\) for fixed \(a>0\) and all small \(\delta\), by the sub-Gaussian tail. Conditioning also on the original sign bit of the tested sum costs at most \(\log 2\) in average divergence. This bit need not be produced by the machine. For any independent subdivision of \(I\) we may reveal the complementary rows as well and use the chain rule. Corollary~\ref{changed} applies to the unrevealed rows, with all other transitions fixed. The coefficients are the restriction of \(V_{\cdot l}\), with maximum at most \(d^{-1/4}\) except on an event of vanishing probability by Haar concentration. Remove that event at fixed \(\delta\) by original operator moments. Thus the predictable squared norm of the corresponding flagged score vector given these disclosures and \(T\), divided by \(d\) in expectation, is at most
\begin{equation}\label{smallflag}
                  C'e^{-a/(2\delta)}+o(1).
\end{equation}

The constant Taylor term has known weights bounded by \(C/\delta\), so \eqref{smallflag} controls its signed expectation. A typical numerator of the linear term is
\[
                    \sum_j b_j\sum_{r,i\in I}u_r V_{il}X_{rj}X_{ij},
\]
where \(u\) is a column of \(U\) and \(b_j\) is bounded and determined by the disclosures and report, zero off the flags. Split \(I\) into two parts by independent fair coins. Four times the average with \(r\) in the disclosed part and \(i\) in the other gives all \(r\ne i\) terms. Use the operator norm on the former factor and \eqref{smallflag} on the latter. After division by \(d\delta\) the bound is \(O(\delta^{-1}e^{-a/(4\delta)})+o(1)\).

On the diagonal replace \(X_{ij}^2\) by one. This is exact for signs. For Gaussian entries the error after division by \(d\) is at most
\[
  d^{-1}\|u\|\|V_{\cdot l}\|_\infty
        \|X\odot X-\mathbf1\mathbf1^\top\|_{\op}\|b\|.
\]
The fourth moment of the centered squared-entry operator is \(O(d^3)\) by bounding it by the expected trace of the squared row Gram. Hence this error tends to zero in mean by the Haar maximum bound. The remaining diagonal contribution divided by \(d\) is at most \(C|\sum_{i\in I}u_iV_{il}|\) in absolute value. Average before flagging. The sum has mean zero by orthogonality and variance bounded by \(\delta\|u\|^2\|V_{\cdot l}\|_\infty^2\) conditional on the original variables. This proves \eqref{mask}. Since the displayed \(f\) is bounded and the empirical second moments of fitted scores have bounded expectation, a smooth cutoff proves the linear version as well.
\end{proof}

The score and mark marginal converges to \((G,Y)\) by conditioning on \(V\), using the conditional central limit theorem on the cube. The tests in the lemma span a dense subspace of centered \(L^2\) given each tested mark. Indeed a function orthogonal to them has zero distributional gradient on \(O_y\) by testing against \(h\) times the Gaussian density, hence is constant there. Combining a countable determining family with tightness gives the following two consequences.
\begin{enumerate}
\item In every weak subsequential limit in distribution of the random empirical laws of \((G_j,Y_j,U^\top X_j)\), the first and third variables are conditionally independent given the second, almost surely.
\item For linear \(\phi\), \eqref{mask} extends to other centered tests by \(L^2\) approximation whenever their marked squared approximation errors converge in expectation to the reference errors. Cauchy--Schwarz applies to the two empirical vectors, since the fitted second moments have bounded expectation.
\end{enumerate}
Only the first statement uses the empirical conditional independence conclusion. The second will be applied directly to derivatives of a likelihood.

%% file: axis.tex
\section{The statistic visible to every fitted direction}\label{sec:axis}

Let \(\tau\) also denote the \(d\times k\) matrix with rows \(\tau(Y_j)^\top\). Put
\[
                    t=X\tau/d,\qquad W_0=t(\alpha I+\Gamma)^{-1}.
\]
Analytically we can retain \(t\) to \(o(1)\) in root mean squared Frobenius error by one additional scan of log size \(o(d\log d)\). Round each entry to mesh \(1/(\sqrt d\log d)\) within a ball of fixed sufficiently large radius, using a default on overflow. Prefixes fit the same lattice count \(\exp(O(d\log\log d))\) by volume comparison. Indeed \(\|t\|_{\fro}\le C\|X\|_{\op}/\sqrt d\) and the operator norm has an exponentially small upper tail above a large fixed multiple of \(\sqrt d\). Round in the range of \(\Gamma\) in the column variable. That subspace already contains every \(\tau(y)\). Write \(\widetilde W_0\) for the corresponding approximation.

\begin{lemma}[Selected directions]\label{axis}
For every unit \(w\) selected from the terminal state, public tape, marks and the rounded statistic,
\[
                       \E\|(V-W_0)^\top w\|^2=o(1).
\]
The same holds for uniformly bounded vectors.
\end{lemma}
\begin{proof}
First use differentiable channels. Fix the data, marks, tape and all columns of \(V\) except \(v_l\). The selected \(w\) is fixed as \(v_l\) varies on its conditional prior sphere. With \(P=I-VV^\top\), put \(b=V^\top w\) and \(a_{jl}=\partial_l\log p_{Y_j}(G_j)\). For bounded \(\psi\) of bounded directional derivative in the sphere variable, integrate against the likelihood on that sphere. The linear coordinate \(v_l^\top w\) has spherical Laplacian eigenvalue \(-(n-k)\), giving
\begin{equation}\label{ibp}
 \frac{n-k}{d}\E[\psi b_l]=
    \frac1d\E\langle Pw,\nabla_l\psi\rangle+
    \frac1d\E[\psi\, w^\top P X a_{\cdot l}].
\end{equation}
In the binary case the logistic derivatives are bounded and the identity is applied to the actual finite product probabilities. It does not differentiate a state update.

The Gaussian conditional mean of the derivative given \(Y_j\) is \(\tau_l(Y_j)\), by integration by parts. The centered part disappears in \eqref{ibp} by Lemma~\ref{centered} with \(U=Pw\) and a linear test. Indeed on Gaussian data the required squared approximation errors use the exact reference marginal, and on binary data the bounded continuous logistic derivative and compact tests give convergence by the conditional central limit theorem. The multiplier \(\psi\) may be used here by the absolute value in \eqref{mask}. Since \(V^\top t\to\Gamma\) in mean square by the score and mark law of large numbers,
\[
                  \E\psi\,\{(\alpha I+\Gamma)b-t^\top w\}_l=o(1).
\]
Use a smooth bounded saturation of the bracket as \(\psi\). Its directional derivative is bounded at fixed data. Uniform fourth moments permit removal of the saturation. This proves the assertion for these channels.

For sign labels write \(V=v\). Split each sign likelihood into a smooth part and a remainder. For the positive sign use the square of a smooth cutoff supported on a compact subinterval of the positive half-line and positive throughout its interior, increasing in coverage to the half-line. Reflect for the other sign. Choose the cutoff so the rough remainder has Gaussian probability \(\eta\) over both signs. Reveal the type of each column, all rough columns and the projection \(z=P_R v\) onto their span \(R\) for the proof. Each smooth likelihood has finite derivative information at fixed cutoff. Its centered derivative may be used in Lemma~\ref{centered} for its type with conditional Gaussian mean subtracted. For the cube the mark-weighted squared log derivative is four times the squared derivative of the cutoff on the interior and extends continuously by zero at the endpoints. Thus the squared approximation errors converge here as well.

We record the estimates justifying removal of the rough columns. Conditional on a typical \(v\), the fraction of rough examples approaches \(\eta\) in probability by the conditional central limit theorem, also with a weight \(G_j^2\) by uniform fourth moments. With probability tending to one, every submatrix of at most \(2\eta d\) columns has smallest singular value at least \(c\sqrt n\) for small enough fixed \(\eta\). For each fixed unit combination the squared norm concentrates at \(n\) with fixed relative-error exponent of order \(n\) by independent sub-Gaussian rows. Use a fixed sufficiently fine net per support and \(\exp(O(\eta d\log(1/\eta)))\) supports. Consequently
\[
                \|z\|^2\le (c^2 n)^{-1}\sum_{\rm rough}G_j^2=o_\eta(1).
\]
Here \(o_\eta(1)\) means convergence to zero in probability in the successive limits dimension first and then \(\eta\downarrow0\).

Write \(m_\eta\) for the positive smooth conditional Gaussian score mean,
\(t_\eta=m_\eta X_{\rm smooth}Y_{\rm smooth}/d\) and
\(\beta_\eta=(1-\eta)m_\eta^2\). We have \(m_\eta\to\sqrt{2/\pi}\),
\(v^\top t_\eta\to\beta_\eta\), and \(\|t_\eta-t\|=o_\eta(1)\) by the row operator bound. Also \(\|P_R t_\eta\|=o_\eta(1)\). For this last assertion, condition on \(v\), the type list and the rough examples. The remaining columns are independent with bounded covariance operator at fixed small \(\eta\) by the lower bound on the smooth marginal probabilities. Thus the projected fluctuation costs \(O(\dim R/d)\) in squared mean. Each smooth conditional mean is \(m_\eta Y_j v+o_P(1)\) in norm. For normals this is exact. For fair signs and a smooth mark weight \(p\), expand in the omitted scalar \(v_i X_{ij}\) to get
\[
       \E[X_{ij} p(v^\top X_j)\mid v]
        =v_i\,\E[p'(v^\top X_j)\mid v]+O_\eta(v_i^2).
\]
Use \(\sum v_i^4=o_P(1)\), the conditional central limit theorem and normal integration by parts, then divide by the mark probability.

On the residual sphere of radius \(s=\sqrt{1-\|z\|^2}\) use
\(P_*=I-P_R-(v-z)(v-z)^\top/s^2\). Restrict to \(s\ge1/2\) and at most \(2\eta d\) rough columns. At fixed data and types the rough likelihood depends only on \(z\), so integrate the \emph{joint} likelihood over this residual sphere. This avoids any differentiation of the rough factors or of normalized type probabilities. As in \eqref{ibp}, the derivative of \(\psi\) costs \(O(1/d)\). The centered derivative contribution is \(o(1)\) at fixed \(\eta\), now using \(U=P_* w\), permissible since \(P_*v=0\) and the other types are revealed to the analyst. Hence
\[
 \E\psi\left\{\frac{n-\dim R-1}{ds^2}(v-z)^\top w-w^\top P_*t_\eta\right\}
                 =o(1)
\]
on the stated restrictions. The bracket differs from
\((\alpha+2/\pi)v^\top w-t^\top w\) by \(o_\eta(1)\), also in first mean on restriction by uniform moment bounds. The restricted event has probability approaching one in the successive limits. Use a bounded saturation of this latter residual as before to conclude.
\end{proof}

%% file: price.tex
\section{How much of a marked sum can be reported?}\label{sec:price}

We need a bound that holds simultaneously over data-selected sparse heads. It will be used first without any head for prediction. A projection selected by the report means a member of a list fixed by public information and the candidate support. No unpriced continuous information about the selected coefficients may change this list.

\begin{lemma}[Projection price]\label{attrib}
Fix \(h_d=o(d)\), a bounded Frobenius norm and fixed widths. A head uses at most \(h_d\) features with coefficients inside this bound, and \(H_j\) is its vector of fitted scores. Denote the remaining rows by \(X_t\). Fix a bounded vector function \(b(Y,H)\) of dimension \(m\), Lipschitz in \(H\) at each mark. Put
\[
 T_b=d^{-1}X_t b,\qquad
 M_b=\E bb^\top,\qquad A_b=\E[G b^\top],\qquad
 J_b=\alpha M_b+A_b^\top A_b.
\]
In the first expression the \(d\) evaluations form the rows of \(b\). In the expectations the head at those coefficients is evaluated on fresh independent coordinates of the design, independently of the reference \((Y,G)\). Uniformly over the indicated heads, \(T_b^\top T_b=J_b+o_P(1)\). Where \(J_b\) is bounded below by a fixed positive multiple of the identity and \(r<\infty\), simultaneously for each orthoprojector \(P\) of bounded rank on the remaining coordinates selected from at most \(2^{B+o(n)}\) alternatives determined by marks, support and tape,
\begin{equation}\label{paid}
   \det(I-J_b^{-1/2}T_b^\top P T_b J_b^{-1/2})
                     \ge 2^{-2r}-o_P(1).
\end{equation}
The subtracted matrix is positive semidefinite and at most \(I+o_P(1)\).
\end{lemma}

\begin{proof}
First consider an orthonormal \(m\)-frame uniform in \(n_t=n-o(n)\) coordinates and a fixed projection of rank \(l\). Its \(l\times m\) block \(U\) in that projection has density proportional to
\(\det(I-U^\top U)^{(n_t-l-m-1)/2}\) on the open contraction ball. To derive it, reveal columns in sequence. For the next column, the covariance shape of the coordinate projection from the orthogonal complement is \(I_l-U_0 U_0^\top\), with \(U_0\) the preceding block. Apply the density for the first \(l\) coordinates of a uniform sphere in dimension \(n_t-\#\{\text{previous columns}\}\), rescaled by this shape's square root. The Schur complement formula gives the ratio of successive determinants, and the Jacobian makes the powers telescope. The logarithm of the normalizing factor is \(O_{l,m}(\log n)\) by integrating on a ball of radius \(1/\sqrt n\). Thus any fixed positive downward violation of \eqref{paid} has exponentially small probability even after union over the indicated list, whenever the frame is uniform conditional on the information fixing that list.

Support choices and coefficient nets at each fixed mesh \(\epsilon\) have log size
\[
 O\big(h_d\log(en/h_d)+h_d\log(C/\epsilon)\big)=o(d)
\]
for positive \(h_d\), with a singleton at zero. Use the operator bound on \(X\) and the Lipschitz property to extend from the nets, both for empirical quantities and in population \(L^2\). On one common teacher event every such support carries \(o(1)\) teacher energy by Cauchy--Schwarz and \(\sum_i\|V_{i,\cdot}\|^4=O_P(1/n)\). Also \(\max_i\|V_{i,\cdot}\|=O_P(\sqrt{\log n/n})\). Choose common deterministic envelopes with probability tending to one. We give the probability estimates at each fixed tolerance before decreasing the mesh.

\paragraph{Gaussian entries.}
For fixed support and coefficients, condition on the head rows, marks and teacher scores. Jointly rotating all undisclosed rows of \(X\) and \(V\) leaves this conditioning invariant. The polar frame of \(T_b\) is therefore uniform on the full rank event even given the Gram and those data. This proves the price with the actual Gram.

To identify the Gram, fix \(V\) on the common event. The empirical averages \(d^{-1}\sum_j G_j b_j^\top\) and \(d^{-1}b^\top b\) are exponentially concentrated by independence, Gaussian score tails and bounded tests. Their means agree to vanishing error with \(A_b,M_b\) uniformly: subtract the head's Gaussian linear regression on \(G\) and add that same loading on an independent copy of \(G\). The loading norm vanishes by the sparse teacher bound. Given \(V\), head, marks and scores, the remaining columns are Gaussian on the score constraint. With \(V_t\) the remaining teacher rows, the component of \(T_b\) in the teacher span is
\(V_t(V_t^\top V_t)^{-1}\) times the empirical score average less the contribution of the head rows to that average. The latter is \(o_P(1)\) uniformly by the operator bound and sparse teacher mass. Since \(V_t^\top V_t=I+o_P(1)\), this part contributes \(A_b^\top A_b\) to the Gram. The independent perpendicular Gaussian contribution has Gram \(\alpha M_b+o_P(1)\) by conditional concentration, with exponentially small fixed-tolerance errors. This also proves convergence of empirical mark and head test averages used here.

\paragraph{Binary entries.}
Write \(v=V\), \(u=v_t/\|v_t\|\) and use auxiliary marks \(Y^0\) generated by the remaining rows and direction \(u\), with the same underlying uniforms in the logistic case. The number of changed marks is \(o_P(d)\) uniformly over supports. The squared empirical difference of the scores divided by \(d\) tends to zero uniformly by the operator bound and sparse teacher mass. For signs, use a fixed margin about zero and then shrink it by the conditional central limit theorem for the original scores. For logistic marks use the Lipschitz probability and the fraction of uniforms in a fixed neighborhood of the original thresholds. This changes \(T_b\) by \(o_P(1)\) uniformly. For a given tolerance include in the list all reports from strings within \(\epsilon d\) of \(Y^0\). This costs at most \(d H_2(\epsilon)+o(d)\) bits, where \(H_2\) is binary entropy, absorbed by choosing \(\epsilon\) small compared with the determinant slack.

For fixed support \(u\) is Haar independent of head entries and \(Y^0\), since the auxiliary marks are conditionally fair by symmetry for almost every \(u\). Temporarily evaluate \(b\) at \(Y^0,H\), and put
\(M_d=b^\top b/d\), \(A_d=d^{-1}\sum_j\tau(Y_j^0)b_j^\top\). These averages concentrate exponentially at \(M_b,A_b\). We compare \(T_b\) with
\begin{equation}\label{proxy}
                  T_*=u A_d+d^{-1/2}Z M_d^{1/2},
\end{equation}
where \(Z\) is standard Gaussian independent of \(u\), marks \(Y^0\) and head rows. Conditional on the head and \(Y^0\) this proxy is rotation invariant, with exponentially concentrated Gram about \(J_b\). Apply the polar estimate to the proxy \emph{without} conditioning on the common teacher event.

Here is the coupling estimate needed for the comparison. At fixed \(u,Y^0\) each remaining column has density bounded by two relative to product signs. Couple it successively to a fresh independent sign column by maximally coupling each conditional bit to a new fair bit. The expected number of mismatches is \(O(\sqrt n)\) by the chain rule for divergence, Pinsker's inequality and Cauchy--Schwarz. The conditional column mean is \(u\tau(y)+o(1)\) in Euclidean norm, uniformly on the typical event. The smooth case follows by the coordinate Taylor estimate of Section~\ref{sec:axis}. For the step approximate by a fixed smooth transition near zero. Bessel's inequality for independent signs bounds the Euclidean error in the unnormalized mean by the root mean squared transition error, small by the uniform central limit theorem as \(\|u\|_\infty\to0\). Shrink the transition width after dimension.

For each mark the centered coupled difference has covariance trace \(O(\sqrt d)\) and a uniform directional sub-Gaussian proxy by the density bound and Cauchy--Schwarz. Use independent couplings across columns. For each component of \(b\), the weighted average of centered differences has norm below any fixed tolerance except with probability exponentially small in \(d\). Indeed remove the span of eigenvectors of the two difference covariances with eigenvalues above \(d^{-1/4}\), of total dimension \(O(d^{3/4})\). On this span a fixed net and ordinary sub-Gaussian tails suffice. On its complement every directional variance is \(O(d^{-1/4})\). The moment generating functions of bounded multiples at any fixed parameter tend uniformly to one by \(|e^x-1|\le |x| e^{|x|}\) and Cauchy--Schwarz. Choose a sufficiently large fixed parameter so the Chernoff exponent at the desired tolerance dominates a half-net of the entire sphere.

Finally each row of the fresh signs times \(b/\sqrt d\) can be coupled to \(N(0,M_d)\) with squared error tending to zero in expectation uniformly over bounded arrays. This follows by the fixed-dimensional triangular array central limit theorem and uniform square tails, along subsequences where \(M_d\) converges, including singular limits. Use independent row couplings. Their squared errors have bounded exponential moments at a common small positive parameter. The moment generating functions therefore tend to one at a smaller fixed parameter. Chernoff's bound gives exponentially small fixed-tolerance error after averaging. Extra independent kernel coordinates represent this Gaussian side as in \eqref{proxy} even at rank loss.

The couplings are needed separately for each fixed support and mesh point. Their error exponents need cover only the subexponential nets. Only the polar estimate is unioned over the exponential report list. This order of operations and removal of the exceptional teacher event once give the two assertions.
\end{proof}

%% file: fresh.tex
\section{Fresh decisions}\label{sec:fresh}

\begin{proof}[Proof of Theorem~\ref{th:fresh}]
Work on the range of \(Q\), using zero extensions. Lemma~\ref{attrib} without a head and with \(b=\tau\) gives \(t^\top t=\alpha\Gamma+\Gamma^2+o_P(1)\), hence \(W_0^\top W_0=Q+o_P(1)\). Further, \(W_0 Q^{-1/2}=t(\alpha\Gamma+\Gamma^2)^{-1/2}\) on this range. The rank zero case simply has \(W_0=0\).

\paragraph{A refinement that captures directional information.}
From the state, marks and tape, analytically disclose \(o(n)\) further bits computed with \(\widetilde W_0\). At each step choose a measurable leading eigenvector of the conditional covariance of its vectorization and disclose the projection on mesh \(1/n\), clipped to \([-n,n]\). Conditional total variance drops in expectation by at least the expected leading eigenvalue less \(O(n^{-2})\), by prediction with that scalar and the uniform fourth moment. Among the first \(\lfloor\sqrt n\rfloor\) records before a step, take the deterministic index minimizing this expected eigenvalue. It tends to zero since the initial trace has bounded expectation.

Write \(\cF\) for that record and \(M=\E[\widetilde W_0\mid\cF]\). For \(R=W_0-M\) and also for \(R=V-M\),
\[
           \E\|\E[RR^\top\mid\cF]\|_{\op}=o(1).
\]
Indeed, sum the covariance estimates for finitely many columns, use the rounding bound, then apply Lemma~\ref{axis} to the conditional maximizing vector for \(V-W_0\). Thus for \(P\) the projector onto the columns of \(M\), \(P W_0=M+o_P(1)\). It follows that \(K_\cF=M^\top M\preceq Q+o_P(1)\). The list of possible projectors given marks and tape has size at most \(2^{B+o(n)}\). By \eqref{paid}, \(Q^{-1/2} K_\cF Q^{-1/2}\) has distance tending to zero in probability from the feasible set for \(H\), also at infinite rate without the determinant constraint. This follows by compactness on the fixed range. Henceforth restrict to an event of probability tending to one where \(K_\cF\preceq(1-\eta)I\) for some \(\eta>0\), possible since \(\alpha>0\).

\paragraph{Comparison for arbitrary predictors.}
Draw two conditionally independent copies \(V_1,V_2\) of the teacher given \(\cF\). Their mutual cross Gram and each \(V_i^\top M\) are \(K_\cF+o_P(1)\). For instance, condition on the second copy and use the operator estimate above for the first, then test the second on the columns of \(M\). Their own Grams are identity. In the binary design all three matrices have maximum row norm \(o_P(1)\). For the teacher this follows from its prior. For \(M\) use Jensen and the approximation in probability and second mean of \(W_0\) by a rotated bounded-in-second-mean frame with vanishing maximum row. More directly, the coupling \eqref{proxy} for \(b=\tau\) gives vanishing maximum row in probability, and the fourth moment bound gives convergence in second mean.

Fix one action. First suppose its bounded loss \(g\) is continuous in the vector of new scores. Given the new inputs \(x_j\) and \(\cF\), compare its posterior mean with
\[
          h=\E_Z g\big((M^\top x_j+(I-K_\cF)^{1/2}Z_j)_j\big),
\]
using independent standard normal \(Z_j\). Their difference tends to zero in mean square. Expand the square as the expected product of \(g((V_i^\top x_j)_j)-h\) for the two conditional copies. Given the three matrices, projections of the independent new inputs are jointly Gaussian or have the same limits by the triangular array central limit theorem. At each limiting Gram, conditional on the \(M\) projections, the two sets of score projections are independent with the law defining \(h\), so the product has mean zero. This argument is uniform along convergent subsequences of the bounded Grams satisfying the stated errors. Bad events can be discarded by boundedness.

Take minima over actions. The same convergence for the \(M\) projections shows that the expected minimum conditional loss differs by \(o(1)\) from the expected ideal Bayes risk at \(K_\cF\). The ideal risk is continuous in \(K\), by continuous square roots and integration. The argument extends to the stated losses by approximation with bounded continuous functions in standard Gaussian \(L^1\). The ideal score marginal is fixed, the Gaussian true marginal is exact, and the binary true marginal converges weakly, enough for the stated discontinuity condition. Apply this approximation to the risk itself, so that discontinuous functions need never be evaluated on a surrogate binary score. Minimization over the compact feasible set gives the lower bound, since disclosing the refinement can only help.

\paragraph{A single pass.}
Diagonalize \(H=O\diag(\lambda_i)O^\top\) on the range. The rows of \(U=W_0Q^{-1/2}O\) can be computed at their visits. By the polar argument and \eqref{proxy}, \(U\) is within \(o_P(1)\) in Frobenius norm of a Haar frame under a coupling. Its block Grams for blocks of length \(m=\lfloor\sqrt n\rfloor\), scaled by \(n/m\), approach identity on all but a vanishing fraction of full blocks. Indeed this holds uniformly for the Haar frame by normal representation and exponential tails. The coupling discrepancy averaged over the scaled blocks vanishes, and the last incomplete block has vanishing total energy. These statements persist if each stored entry is rounded on mesh \(n^{-2}\) after clipping at \(n\), with \(O(m\log n)\) buffer bits.

For each positive eigenvalue and each full block take the nearest direction to the corresponding block column among independent uniform points of the unit sphere at rate \(-\log_2(1-\lambda_i)/2\) bits per coordinate. Use independent public lists, of size rounded down to a power of two. At fixed positive finite rate \(s\) the cosine tends to \(\sqrt{1-2^{-2s}}\), since a cap above \(c\in(0,1)\) has log area \(m\log(1-c^2)/2+o(m)\) by the sphere slice density. The remaining direction is conditionally uniform in the perpendicular sphere. Normalize the concatenated vectors \(b_i\) to unit norm, padding the final incomplete block with zeros. The block estimates and Cauchy--Schwarz on the exceptional blocks give
\[
   b_i^\top U_{\cdot j}=\sqrt{\lambda_i}\,\mathbf 1_{i=j}+o_P(1),
   \qquad b_i^\top b_j=\mathbf 1_{i=j}+o_P(1).
\]
Indeed inner products with independent residual directions have mean absolute error of order \(m^{-1/2}\) on good blocks. No simultaneous success on all blocks is needed. The largest entry of each code vector vanishes by the concatenation scaling.

By Lemma~\ref{axis}, \(b_i^\top V=b_i^\top W_0+o_P(1)\). Consequently the observations
\(Q^{1/2}O\diag(\sqrt{\lambda_i})(b_i^\top x)_i\), using zeros in the omitted slots, and the fresh scores have the desired limiting joint law. Use continuous randomized rules approximating an ideal Bayes rule in the limiting observation measure, and the same loss approximation as above. Approach boundary rates from below to fit all buffers and approach eigenvalue one by finite rates, taking diagonal sequences. At rate zero use no observation.
\end{proof}

For a single sign the larger scalar \(K\) is always preferable by Gaussian degradation. The ideal error is the angle divided by \(\pi\) for two standard normals with correlation \(\sqrt K\), giving \eqref{signrisk}. Section~\ref{sec:examples} finishes the comparison.

%% file: pressure.tex
\section{A uniform bound for selected test vectors}\label{sec:pressure}

Return to the product setting of Section~\ref{sec:cuts}. Take total dimension \(n'\le n\), maximum block length \(m=d^{o(1)}\) and reference covariance \(I+o(1)\) in operator norm uniformly for every vector entry. Use a sweep record \(T\) common to the cuts, including any specified boundary states. Both its log size and that at any one cut are bounded by \(b=o(d\log d)\). All extra observations at an entry are included in its product factor.

\begin{lemma}\label{pressure}
Let \(v=v(T)\) be a vector in the unit ball of \(\R^D\). Simultaneously for every bounded-norm \(a\) of maximum block norm \(O(d^{-\gamma})\), at any fixed \(\gamma>0\),
\begin{equation}\label{dual}
    |a^\top Z v|/\sqrt d\le\sqrt{\alpha}\,\|a\|\|v\|+o_P(1).
\end{equation}
The positive excess vanishes in mean. The decoder may also use exact values on a selected set of \(O(d^\eta)\) blocks, \(\eta<1\) fixed, where \(a\) is zero.
\end{lemma}

\begin{proof}
We first fix the environment, including any preassigned disclosed blocks which we remove. Constants in the proof are uniform. The two unit spheres have fixed-mesh nets of cardinality exponential in \(O(d)\), so the directional tail implies \(\|Z\|_{\op}=O_P(\sqrt d)\) with exponential failure above a sufficiently large constant and bounded moments after scaling.

\paragraph{Smoothing the cells.}
Fix \(0<c<\min(\gamma/4,1/16)\). For deterministic bounded \(z\) of block norms at most \(C_0 d^{-c}\) and a decoder with \(\|v\|_\infty\le C_0 d^{-1/2+c/2}\), we claim
\begin{equation}\label{press}
  \E\exp\{\sqrt d\, z^\top Z v-d\|z\|^2\|v\|^2/2\}\le \exp(o(d)).
\end{equation}
Take a smooth bounded function equal to the identity on \([-1,1]\), constant outside \([-2,2]\), and rescale both axes by \(M=d^{3c/4}\), obtaining \(w\). For \(\theta\in\R^D\), tilt each entry by parameter \(z_i w(\theta_j)\), normalizing the exponential separately in each factor, including ancillary observations there. Denote this product law by \(R_\theta\). The parameter norms are \(O(d^{-c/4})\). Under bounded tilts the centered directional tails remain uniformly sub-Gaussian by Cauchy--Schwarz and Jensen, so the third derivatives of the log normalizers are bounded in directional norm by H\"older's inequality. The covariances remain \(I+o(1)\). At \(\theta=\sqrt d\,v(t)\) the sum of log normalizers is \(d\|z\|^2\|v(t)\|^2/2+o(d)\), by Taylor expansion with summed squared parameter \(O(d)\).

For record cells \(C_t\) and standard Gaussian \(U\) put
\[
             F(h)=\sum_t \E_U R_{\sqrt d\,v(t)+\sqrt h U}(C_t).
\]
On bounded nonnegative \(h\)-intervals, \(\log F(h)\ge -O(d)\). Indeed use Jensen relative to the untilted data and independent \(U\), with \(\E\|Z^\top z\|^2=O(d)\) and \(\E\sum_j w(\theta_j)^2=O(d)\). Normalize the displayed terms as a joint law of \(t,U\), and draw data under \(R_\theta\) conditional on \(C_t\). The mean cost \(-\log R_\theta(C_t)\) is at most \(b-\log F(h)\) by the entropy of \(t\) and nonnegative conditional divergence for \(U\). Given \(t,U\), separation still holds because \(t\) is common and the underlying law is product.

Write \(s_j=\sum_i z_i^\top(Z_{ij}-\E_{R_\theta}Z_{ij})\). Gaussian convolution in the parameters gives
\[
 2(\log F)'(h)=\E\sum_j\big\{w'(\theta_j)^2
       (s_j^2-\Var_{R_\theta}s_j)+w''(\theta_j)s_j\big\}
\]
under the normalized law. Differentiation, including from the right at zero, is justified in each finite dimension by bounded clipping and exponential moments. The expectation of the first term summed over \(j\) is at least \(-o(d)\) by \eqref{vc} in this environment, rescaling \(z\) and the bounded multipliers, since squared means are nonnegative. By the square moment entropy bound \(\E\sum_j s_j^2=O(d+b)\). The second term costs \(O(\sqrt{d(d+b)}/M)=o(d)\).

For large fixed \(h\) compare the translated parameter densities at \(\sqrt h\,U\) with the centered one of covariance \(h I\). The maximum ratio is at most \(\exp(\sqrt{d/h}\|U\|)\). At a common parameter the cells exhaust probability. Gaussian concentration gives
\(d^{-1}\log F(h)\le h^{-1/2}+1/(2h)\).
Integrate the lower derivative bound, let dimension grow and then send \(h\) to infinity. The expansion at zero proves \eqref{press}.

\paragraph{Small coordinates of the decoder.}
Take \(c<b_0<\min(\gamma,1/4)\). For \(v\) as in \eqref{press} put \(y=Zv\) and keep just the blocks of norm at most \(d^{1/2-b_0}\). At each fixed tolerance with exponentially small failure,
\[
                   \|y_{\rm kept}\|^2\le n\|v\|^2+o(d).
\]
First use 1 instead of \(\|v\|^2\). Integrate \eqref{press} with this larger penalty against \(z\sim N(0,t I/d)\) restricted to a large fixed ball and all block norms at most \(d^{-c}\). Averaging over whole-block sign flips allows dropping any blocks of \(y\) in a pointwise lower bound for this integral, since the factors are hyperbolic cosines. Completing the square for the retained vector gives
\[
             (1+t)^{-n'/2}\exp\{t\|y_{\rm kept}\|^2/(2(1+t))\}
\]
times a probability approaching one uniformly on the operator event. The shifted Gaussian has covariance \(tI/(d(1+t))\), bounded mean norm and maximum block mean norm \(O(d^{-b_0})\). A fixed excess over \(n/d\) in the energy per \(d\) therefore makes the display exponentially large at sufficiently small fixed \(t>0\). For homogeneity use \(v/u\) on \(\|v\|\le u\) and zero elsewhere at finitely many positive upper mesh bounds \(u\), allowing the fixed factor \(1/u\) in the retained threshold. Then refine the mesh.

\paragraph{Large coordinates and the cross term.}
For general \(v\) let \(J\) consist of the coordinates above \(d^{-1/2+c/2}\) in absolute value. Then \(|J|\le d^{1-c}\). Set \(y=Z_{J^c}v_{J^c}\), using subscripts here for columns. Simultaneously over these supports, \(\|Z_J\|_{\op}\le\sqrt n+o_P(\sqrt d)\). For a fixed unit \(u\) there, \(\E\|Z_Ju\|^2\le n(1+o(1))\). The independent squared block norms have centered absolute moments of order \(p\) bounded by \(p!(C m_i)^p\), by scalar tails and Minkowski. Bernstein's inequality gives failure \(\exp(-\Omega_\epsilon(d/m))\) at fixed excess \(\epsilon d\). Fixed meshes and all supports cost log size \(O_\epsilon(d^{1-c}\log d)\), after which one can refine. Also the operator norm restricted further to any \(O(d^\zeta)\) blocks, fixed \(\zeta<1\), is \(o_P(\sqrt d)\) uniformly, by two nets and the subexponential support counts.

For a fixed such \(J\) and a mesh point \(u\) in its ball, condition on those columns, including their ancillary observations. Set \(z=Z_Ju/\sqrt d\), setting it to zero beyond a large constant norm and discarding blocks of norm above \(d^{-c}\). Only \(O(d^{2c})\) blocks are discarded within the bound, at negligible cost by the preceding submatrix estimate. In the remaining experiment the prescribed observations are known transitions. Zero the decoder if the remaining coordinates exceed the small-coordinate restriction. Apply \eqref{press} to both signs of a small constant times \(z\), giving exponential tails at every fixed tolerance for \(z^\top y/\sqrt d\). Integrate before taking the union over supports and mesh points. Extend by the operator bound. Thus the cross term of \(y\) with the sparse projection is \(o_P(d)\). The \(O(d^{2b_0})\) removed blocks of \(y\) carry negligible sparse energy as well. The retained total energy is at most \(n\|v\|^2+o_P(d)\). On removed blocks \(a\) has norm \(O(d^{b_0-\gamma})=o(1)\), proving \eqref{dual}.

For selected exact disclosures carry out the proof at every proposed support, conditioning on those blocks and using valid decoder defaults on every record. Integrate before testing selection. The log number of supports \(O(d^\eta\log d)=o(d/m)\) fits even the weaker Bernstein exponent. Operator moments give the mean statement.
\end{proof}

\subsection{Residuals of small coefficients}

We need a second consequence of the path bound. In the same product experiment with \(D=d\), let the report select a bounded Frobenius array \(A\) of fixed width, with maximum block norm \(O(d^{-\gamma})\), zero on any disclosed blocks. Here the selection uses the discrete report and environment. Split the blocks greedily into at most \(q\) consecutive parts of squared mass at most \(C'/q\), padding with empty parts. Use trace mass over the columns, \(C'\) larger than twice the total bound, and \(q\to\infty\) sufficiently slowly that \(q\ll d^{2\gamma}\) and \(q(b+1)=o(d\log d)\). Record these boundaries and their full cuts. Write \(\cF\) for all this information, including the environment and exact selected disclosures. Conditional on \(\cF\) the parts are independent.

\begin{lemma}[Innovation]\label{innov}
Let \(D_A=\E[Z^\top A\mid\cF]\), and let \(E_j\) be the transpose of row \(j\) of \(Z^\top A-D_A\). For each family of \(\cF\)-measurable functions \(\phi_j\) with a common bound and Lipschitz constant,
\[
 \frac1d\sum_j\{\phi_j(E_j)-\E_N\phi_j((A^\top A)^{1/2}N)\}
                       \ \longrightarrow\ 0
 \quad\text{in probability}.
\]
The squared norm at a uniform index is uniformly integrable. Pairing a column of this centered matrix with an \(\cF\)-measurable vector of norm \(O_P(\sqrt d)\) gives \(o_P(d)\).
\end{lemma}

\begin{proof}
For a fixed linear combination \(a\) of the columns let \(s^2=\|a\|^2\), and write \(Y_{hj}\) for the uncentered sum on part \(h\) in column \(j\). Under the original product law, uniformly over the permitted choices, we have
\begin{align*}
 \sum_{j\in J,h}Y_{hj}^2&=|J|s^2+o_P(d) \qquad (J\subseteq\{1,\ldots,d\}),\\
 \sum_{h,j}Y_{hj}^2\mathbf 1_{\{|Y_{hj}|>\epsilon\}}&=o_P(d)
                       \qquad(\epsilon>0).
\end{align*}
For fixed coefficients and partition the entries are independent with proxies \(O(1/q)\). The first bound has fixed-tolerance failure \(\exp(-\Omega_\epsilon(dq))\) by Bernstein for their squares. Fixed meshes inside the allowed coefficient sets, partitions and masks cost \(\exp(O_\epsilon(d))\). For any two coefficient choices on the same partition the difference of part arrays in Frobenius norm is at most \(\|Z\|_{\op}\) times the coefficient distance by disjoint supports. This extends the estimate. On the operator event there are at most \(C_\epsilon d\) entries above \(\epsilon\). For all masks of that size among the \(qd\) cells apply the same estimate against expectation \(O_\epsilon(d/q)\), paying log size \(O_\epsilon(d\log(e q))\). The bounds hold in mean by the operator moments.

After fixing the discrete record, the entropy chain rule of Section~\ref{sec:cuts} permits the exact disclosures in \eqref{vc} on the remaining blocks. The overall mean entropy cost is \(o(d\log d)\). Apply that estimate inside this environment with multipliers one. The reference variance trace is \(ds^2+o(d)\). By conditional independence the actual variance trace is the sum of the part variance traces. Comparing with the first estimate above for all columns gives
\(\E\sum_{h,j}\E[Y_{hj}\mid\cF]^2=o(d)\).
Using all column masks now shows that the conditional covariance of the sum has diagonal within \(o_P(d)\) in summed absolute difference of \(s^2 I\).

For each unit vector \(u\) the sum over parts of squared uncentered inner products against \(u\) is bounded by \(C'\|Z\|_{\op}^2/q\). This follows by the part mass bound and disjointness. The conditional covariance thus has operator norm \(o_P(d)\). In the vector problem the flattened covariance is positive semidefinite, with operator norm at most the sum of the marginal operator norms by Cauchy--Schwarz. Its trace is \(O_P(d)\), so its sum of squared entries is \(o_P(d^2)\). This proves the pairing assertion by conditional Chebyshev and shows that two independent uniform indices have vanishing cross covariance in probability. Polarizing the diagonal estimates gives covariance \(A^\top A+o_P(1)\) at either index.

The second estimate and the bound on part means imply conditional Lindeberg in probability at a uniform index, by splitting at half the tolerance before centering. The conditional triangular array central limit theorem at one and two indices gives Gaussian approximation in bounded Lipschitz distance, jointly with independent copies in the two-index test. To see the uniformity, pass along any convergent sequence of the bounded covariance parameters on which the errors vanish. This includes singular limits. Expanding the first two moments of the empirical difference using these indices proves the claim even for varying tests fixed by \(\cF\). Finally the expected second moments at a uniform index match those of the Gaussian comparison up to \(o(1)\) by the trace calculation. Truncation gives uniform integrability.
\end{proof}

%% file: strips.tex
\section{One grouping of features for both designs}\label{sec:strips}

The marks depend on a few global sums per example. Our aim is to fix those sums locally without fixing most of the usable design. For a Gaussian sample this is a projection. For a sign sample exact real sums could identify every entry, so we add a small amount of independent noise.

\begin{proposition}\label{decomp}
For every bounded Frobenius report \(W\), split off a head of at most \(d^{1/3}\) rows chosen by the report and independent offsets. Write \(C\) for the remainder, extended by zeros, and put
\[
     S=C^\top C,\quad L=V^\top C,\quad R=S-L^\top L,
                 \quad H=X^\top(W-C).
\]
There is an auxiliary \(d\times l\) displacement \(D\) with
\begin{equation}\label{empirical}
 D^\top D/d\preceq\alpha R+o_P(1)I,\qquad
             X^\top W\ \simeq\ H+GL+D+NR^{1/2}.
\end{equation}
Here \(G\) has score rows. The comparison replaces each atom by its Gaussian mixture using a fresh standard normal row. The symbol \(\simeq\) denotes \(o_P(1)\) quadratic Wasserstein distance jointly with the empirical marks, \(G,H,D\). Under the polynomial row bound take \(C=W,H=0\).
\end{proposition}

\begin{proof}
Write \(b=O(p(B+1))\) for the original cut cost. Choose \(q\to\infty\) so slowly that \(q\le\log d\) and \(q^2(b+1)=o(d\log d)\). Make \(q\) consecutive strips, each containing \(M=\lfloor n/(qs)\rfloor\) chunks of \(s=\lceil(\log d)^{40}\rceil\) rows. Reveal the fewer than \(qs\) trailing rows. Give each strip an independent uniform cyclic shift in chunks. Combine chunks with equal shifted position into one block \(I\). We call these blocks bundles. In bundle order each original sweep uses at most \(2q\) scans, one per monotone piece of a strip, ignoring the unused rows. The visits within one chunk are internal to its transition. Thus we can afford \(q\) further partition cuts of the kind in Lemma~\ref{innov}, each with the enlarged crossing record. The learner sees none of these offsets or disclosures.

\paragraph{A geometric estimate.}
With probability tending to one every complete chunk \(K\) satisfies
\[
               sI_k/(2n)\preceq V_K^\top V_K\preceq 2sI_k/n
\]
by Gaussian representation of the uniform frame, fixed-width concentration and a union bound. Put \(U=W-VV^\top W\). The matrices \(a_K=V_K^\top U_K\) sum to the negative trailing contribution, and their total squared Frobenius norm is at most \(2s\|U\|_{\fro}^2/n\). Conditional on \(W,V\), a given bundle uses independent uniform choices within its strips. If \(P_I\) projects onto the local teacher columns, then on the chunk event
\[
  \E_{\rm shifts}\sum_I\|P_I U_I\|_{\fro}^2
 \le\frac{2n}{qs}\left(\frac{2s}{n}\|U\|_{\fro}^2+
          \frac{\|V_{\rm trail}^\top U_{\rm trail}\|_{\fro}^2}{M}\right)=o(1).
\]
Indeed the summed variances are at most the chunk square sum, and each bundle mean is the total divided by \(M\).

In the general case take the trailing rows and bundles with \(\|W_I\|_{\fro}>d^{-1/8}\) as head. There are at most \(O(d^{1/4})\) such bundles. In the diffuse case set aside only the trailing rows, at cost \(o(1)\) in coefficient norm, restoring them at the end. The omitted teacher norm is \(o_P(1)\) uniformly by the fourth moment bound of Section~\ref{sec:price}. Consequently the locally complementary coefficients \(A_I=(I-P_I)C_I\), extended by zeros, satisfy
\begin{equation}\label{orthpart}
          \|A-(C-VL)\|_{\fro}=o_P(1),\qquad A^\top A=R+o_P(1).
\end{equation}
In fact, first project \(W-VV^\top W\) on the retained bundles, where restricting the sum only decreases the error. The lost loading and the teacher component on omitted rows then have vanishing norm. The maximum bundle norm of \(A\) is \(O(d^{-1/8})\), or \(O(d^{-a/2})\) under the row bound.

\paragraph{Local conditioning.}
For both designs fix the teacher, offsets, trailing data and tape. In the Gaussian case reveal each \(V_I^\top X_{Ij}\) and the marks. In fixed orthonormal coordinates of the local complements the remaining entries are independent standard normals.

In the binary case write \(u=V_I/\|V_I\|\) and reveal
\[
              y_{Ij}=u^\top X_{Ij}+\sigma Z^0_{Ij},
             \qquad \sigma=d^{-4},
\]
with independent standard Gaussian noise. Form surrogate scores by summing these observations times \(\|V_I\|\) and adding the trailing contribution. Use the original independent labeling uniforms for the surrogate marks. Given teacher and offsets the perturbation of each score has standard deviation at most \(\sigma\). With probability tending to one no mark changes, by the bounded density of a Haar projection of a fixed sign column and a union bound at tolerance \(d^{-2}\), or by logistic continuity. The empirical score change tends to zero in root mean square. Condition on the noisy disclosures and surrogate marks, never on agreement. The sign vectors at bundle-column entries are conditionally independent. Use \eqref{orthpart} on the original run and transfer it by agreement to the surrogate run. This avoids assuming independence of the shifts from the surrogate report.

\paragraph{The noisy sign slice.}
We give details of the uniform estimates used here. Write \(m=qs\), \(u=g/\|g\|\), with \(g\) standard normal in \(m\) dimensions, the marginal representation for each bundle at fixed offsets. Outside probability \(O(d^{-12})\) per bundle, \(\|g\|\asymp\sqrt m\), \(\max |g_i|\le C_0\sqrt{\log d}\) and
\[
          \sum_i\sin^2(tu_i)\ge c\min(t^2,m),\qquad |t|\le d^6,
\]
even omitting any fixed multiple of \(\log d\) terms. For \(r=t/\|g\|\) with \(|r|\ge 1/(2C_0\sqrt{\log d})\), use a mesh of spacing \(d^{-10}\) through \(d^7\). The mean per term is \((1-e^{-2r^2})/2\), Hoeffding's exponent is at least of order \(m/\log^2 d\), and the derivative bound and omissions give negligible errors. For smaller \(r\) use the small-angle lower bound and retained squared mass.

With \(y=y_{Ij}\), restrict to \(|y|\le K\sqrt{\log d}\), simultaneous with probability tending to one for large \(K\) by unconditional tails. Tilt by \(y\) times the noisy scalar, which does not change the conditional law at \(y\). At frequencies \(|t|\le\log d\) its characteristic function centered at \(y\) under this tilt is
\[
 e^{-\ii ty+\ii\sigma^2yt-\sigma^2t^2/2}
       \prod_i\frac{\cosh((y+\ii t)u_i)}{\cosh(yu_i)}
  =e^{-t^2/2}\{1+O((\log d)^5/m+\sigma^2(\log d)^2)\}.
\]
Expand the log cosines using \(\sum u_i^4=O(\log d/m)\). Inserting the vector of signs multiplies by the vector of hyperbolic tangents at \((y+\ii t)u_i\), within \(O((\log d)^4/m)\) in norm of \((y+\ii t)u\). The second moment multiplier is its outer square without conjugation with diagonal reset to one, within \(O((\log d)^5/m)\) in operator norm of \(I+(y+\ii t)^2 uu^\top\). From \(\log d\) through \(d^6\) the product is superpolynomially small by the sine estimate, since each squared modulus without insertion is \(1-\sin^2(tu_i)/\cosh^2(yu_i)\). This persists with two insertions because each normalized hyperbolic sine has modulus at most one. Beyond that use the noise factor. Fourier inversion and division by the tilted density, bounded below at \(y\), give conditional mean \(yu+O((\log d)^8/m)\) in norm and covariance \(I-uu^\top+O((\log d)^8/m)\) in operator norm.

A further real tilt \(h\) of the sign vector with \(\|h\|\le C_1\sqrt{\log d}\) still gives bounded density above at \(y\). In the modulus bound omit the \(O(\log d)\) indices with \(|h_i|>1\), and use bounded real arguments elsewhere. For larger \(h\) use the trivial \(O(\sigma^{-1})\) bound. Comparing densities before and after this tilt and using the independent sign moment bound after the first tilt gives a conditional centered moment generating function bounded by \(C_2\exp(C_3\|h\|^2)\). Indeed the mean under the first tilt differs from the conditional mean by \(o(1)\). Centered scalar tail expansion absorbs the prefactor into the quadratic constant.

The complementary conditional means must also be negligible for selected directions. Before using the marks, condition only on teacher and offsets. Truncate symmetrically to the stated range. The projected means are then independent centered vectors over \(I,j\) by oddness, of norm \(O((\log d)^8/m)\) since projection kills \(yu\). In a bilinear test by unit vectors \(x,b'\), \(\sum_{I,j}\|x_I\|^2(b'_j)^2=1\). Hoeffding and two fixed nets therefore give operator norm \(o_P(\sqrt d)\) for this array of means. An entrywise Frobenius estimate alone would not give the needed bound.

\paragraph{The budget and the metric.}
Use orthonormal coordinates in each complement for \(A\) and the centered array \(Z\), allowing other observations as ancillary data. On typical environments all uniform product hypotheses hold. Take \(\cF\) as in Lemma~\ref{innov} with exact head disclosures, and \(D=\E[Z^\top A\mid\cF]\). For each unit \(t\) in fitted dimension apply \eqref{dual} to \(At\) with right decoder \(Dt/\|Dt\|\), zero at zero. Conditional expectation and the mean positive excess bound give
\[
              \|Dt\|/\sqrt d\le \sqrt\alpha\|At\|+o_P(1).
\]
Finite nets followed by refinement and \eqref{orthpart} prove the matrix budget. The disclosed support uses only \(O(d^{1/4})\) bundles.

By \eqref{orthpart}, the original operator bound and the projected mean estimate, the fitted array is \(H+GL+Z^\top A+o_P(\sqrt d)\) in Frobenius norm. Replace the scores by the disclosed surrogate if necessary. Lemma~\ref{innov} now applies with the marked coordinates, scores, head and displacement fixed. To pass to quadratic transport, flag rows where any of \(G,H,D\) exceeds \(K\) in norm. Their fraction is uniformly small as \(K\to\infty\) by the second moment bounds. On flagged rows replace only the centered innovation by zero on both sides and match the remaining coordinates identically. The squared cost tends to zero in the successive limits by uniform integrability of the innovation squares and Gaussian tails. On unflagged rows the subprobabilities have equal mass, bounded prescribed coordinates, uniformly integrable innovation squares and vanishing weak discrepancy by using the flag in the tests. Truncation to compact sets gives vanishing quadratic distance there. Restore the removed noise, take \(K\) large and use continuity of the square root for \(R\). Restore any negligible trailing coefficients and transfer back by the surrogate coupling. This proves \eqref{empirical}.
\end{proof}

%% file: laws.tex
\section{Removing the conditioning}\label{sec:laws}

\begin{proof}[Converse in Theorem~\ref{th:laws}]
Apply Proposition~\ref{decomp}. We first establish three properties of every weak limit of the empirical data in \eqref{empirical}. The same properties apply to bounded reports without a Gram constraint.

\paragraph{The head.}
The joint empirical marginal of head scores, marks and hidden scores is close in quadratic distance to the product of the fresh head law at those coefficients and the reference score and mark law. For fixed support and coefficients this follows by conditioning on the teacher, using independence over examples and asymptotic independence within an example. In the Gaussian case use the regression coupling in Section~\ref{sec:price}. In the binary case drop the sparse contribution to the teacher score and use the uniform central limit theorem on the remaining coordinates. The dropped term has uniformly small second moment and sign boundaries have zero limiting mass. This argument can be applied along any sequence on the common teacher event there. At any fixed tolerance empirical bounded tests and second moments concentrate exponentially by boundedness and uniform sub-Gaussian tails. Use support and coefficient nets of log size \(o(d)\), extending by the operator bound in empirical root mean square and isometry in the population metric. A countable family of bounded Lipschitz tests and the second moments suffice for the asserted distance, since the population laws have bounded fourth moments.

For Gaussian features the fresh head is normal. For binary features, sort the coefficient vectors by decreasing norm and pass to limits coordinate by coordinate. After the first \(M\) terms the maximum norm is \(O(M^{-1/2})\). At any fixed Fourier argument the log characteristic function of the tail differs from its Gaussian quadratic term by at most a constant times that maximum times the total squared norm, for large \(M\). Thus limits are exactly sign series plus independent normal noise with the missing covariance. Conversely truncate the series and apportion the remaining covariance among many equal small coefficients along each eigenvector. This gives quadratic convergence and preserves the total covariance, even at rank loss. For orthonormal reports the limiting head covariance is \(I_l-S\) since the head and \(C\) have disjoint rows.

\paragraph{Conditional independence.}
The mark and score marginal converges in quadratic distance by the same column law of large numbers. For a fixed mark the functions \(f\) of Lemma~\ref{centered} span a dense subspace of centered conditional \(L^2\). They are centered by integration by parts. A function orthogonal to all of them has vanishing distributional gradient on the connected interior, since multiplication by the positive normal density maps compactly supported smooth test functions onto themselves there. Hence it is constant almost everywhere. A countable determining collection suffices, also for tests \(\phi\).

Apply the lemma to the head and tail coefficients together after projection off the teacher. These depend only on the original report, teacher, public information and independent shifts. The analytical bundle disclosures do not intervene. Sparse teacher mass gives \(V^\top W=L+o_P(1)\) and the head projection changes scores by vanishing empirical root mean square. It follows in each weak limit that \(G\) is independent of the pair of head and residual tail scores given \(Y\). By \eqref{empirical} the residual tail has the form \(D+R^{1/2}N\), with \(N\) independent also of the head and \(G\). Divide the joint conditional characteristic functions by the strictly positive Gaussian factor, including at singular \(R\). This yields
\[
                           G\ \perp\ (H,D)\mid Y.
\]

\paragraph{The loading.}
Apply Lemma~\ref{axis} to the original \(W\), one column at a time. Then
\[
 (\alpha I+\Gamma)L
       =d^{-1}\tau^\top X^\top W+o_P(1)
       =d^{-1}\tau^\top D+\Gamma L+o_P(1).
\]
Indeed the head is centered at each mark in the limit, the independent innovation has mean zero and \(d^{-1}\tau^\top G\to\Gamma\). The required first moments transfer by bounded empirical second moments. This proves the equality in \eqref{budget}. The inequality follows in weak limits by lower semicontinuity in every direction.

These limit arguments can be read deterministically along realizations on which the countably many test discrepancies vanish, the parameters and weak laws converge and the empirical second moments stay bounded. Such subsequences suffice: failure of the desired distance conclusion with probability bounded below would allow selection of such realizations still exhibiting the failure, by tightness and diagonal extraction. All limiting independence statements concern the particular limiting law on a realization.

\paragraph{A displacement that may lose second moment.}
It remains to get distance to the full region, which does not follow from weak limits alone. Along the realizations just described adjust mark masses to the exact positive probabilities by moving vanishing mass with all coordinates bounded. Such mass is available in each surplus type by tightness. Within each corrected mark replace the joint empirical law by the product of the exact conditional score law and the existing joint head and displacement marginal.

This replacement has vanishing quadratic cost. At continuity thresholds \(\|D\|\le M\), the restrictions have equal masses, vanishing weak discrepancy by the limiting independence and uniformly integrable squares of \(H,G\). Their quadratic cost vanishes. Above the threshold retain \(H,D\) and resample \(G\). That cost vanishes as \(M\to\infty\) by uniform square tails of the score and bounded displacement second moments. Couple \(H\) at each mark to the common limiting head law through a marginal coupling, preserving \(D\) and the new conditional independence.

Use the limiting \(S\), and put \(L'=\E[\tau D^\top]/\alpha\) under the corrected law. It differs negligibly from the empirical loading. The matrix budget now holds up to \(o(1)I\), using the empirical inequality rather than just its weak limit. Replace \(S\) by \((1-\epsilon)S+\epsilon I\), and \(H,D,L'\) by \(\sqrt{1-\epsilon}\) times themselves. This preserves the head prescription, including \(H=0\) in the diffuse case. Choosing \(\epsilon\) tending to zero sufficiently slowly absorbs the matrix error in every direction. By continuity of the square root, bounded second moments and a common Gaussian coupling, the fitted and joint laws have changed by vanishing quadratic distance. These corrected laws belong to the stated set, proving the converse.
\end{proof}

%% file: training.tex
\section{The price of a conditional adjustment}\label{sec:training}

One projection bound gives both convex converses. We project the \emph{reported tail coefficients} onto directions formed from tests of the mark and head. The number of possible reports bounds a determinant. The conditional mean of the displacement identifies the matrix inside that determinant.

\subsection{Which projections can the report select?}

For a report \(W\) use the split in Proposition~\ref{decomp}. Write \(C\) for its tail, deleting the head rows when multiplying by matrices on the tail coordinates, and put \(S_d=C^\top C\). Include the independent shifts in the tape for purposes of analysis. Fix the tape and marks for counting. For each candidate head support \(I\), remove the rows in \(I\) from every possible decoded matrix. The projections onto the column spaces of the results form a list of at most \(2^B\) members of rank at most \(l\). This list is specified before observing which support and report occur. The number of supports with \(|I|\le d^{1/3}\) is \(\exp(o(n))\).

Consequently Lemma~\ref{attrib} applies simultaneously to the actual head and the projection \(\mathcal P_C\) onto the range of the actual \(C\). We use its uniformity over heads and one prescribed list per support. Allowing an observed continuous head value to specify a new list would invalidate the count. In particular the extra observations used in proving \eqref{empirical} play no part in decoding. On binary data the enlargement for changed marks is already included in the proof of Lemma~\ref{attrib}.

Take a fixed vector of tests \(\psi(Y,H)\) as in that lemma. Restrict attention to heads for which \(J_\psi\) is bounded below by a fixed positive multiple of the identity. Write \(T=T_\psi\), \(Q_T=T(T^\top T)^{-1/2}\) and
\[
          U_d=C^\top Q_T Q_T^\top C\preceq S_d .
\]
We work on the high probability event of full column rank of \(T\). Since \(T^\top T=J_\psi+o_P(1)\), we can use the empirical normalization in \eqref{paid}. For every \(a>0\),
\[
\begin{aligned}
 2^{-2r}-o_P(1)
 &\le \det(I-Q_T^\top\mathcal P_C Q_T)\\
 &\le \det\!\big(I-Q_T^\top C(S_d+aI)^{-1}C^\top Q_T\big)\\
 &=\frac{\det(S_d-U_d+aI)}{\det(S_d+aI)} .
\end{aligned}
\]
Indeed \(C(S_d+aI)^{-1}C^\top\preceq\mathcal P_C\) by singular value decomposition. The complements are positive semidefinite, and the last equality exchanges the factors in a rectangular product. At \(r=\infty\) the first lower bound is simply zero.

This form makes loss of rank harmless. If \(S_d\to S\) and \(U_d\to U_*\) along a realization with vanishing errors, first take limits at fixed \(a\). Then \(0\preceq U_*\preceq S\), so both determinants contain the same factor \(a^{\dim\ker S}\) from the kernel. Cancel it and send \(a\downarrow0\). The result is
\[
       \det(I_l-S^{\dagger/2}U_*S^{\dagger/2})\ge 2^{-2r}.
\]
For \(S=0\) the left side is one. This reasoning only inverts nonsingular empirical matrices.

\subsection{Identifying the Gram matrix}

Use the weak limits of Section~\ref{sec:laws} for the original reports. We must price these reports before any correction for lost second moments. In particular the two coefficient matrices used for centered testing are chosen using the original report and independent shifts, before any auxiliary displacement is available. The head projection on the teacher vanishes by the sparse mass estimate, so the loading of the tail and of the full report have the same limit. Write \(S,L,H,D\) for its limiting tail Gram, loading, head and displacement. The limiting fitted score is
\[
                Z=H+D+L^\top G+R^{1/2}N,\qquad R=S-L^\top L .
\]
Here \(N\) is independent of \((G,Y,H,D)\), \(H\) is centered and independent of \((G,Y)\), \(G\perp(H,D)\mid Y\), and \eqref{budget} holds. These conclusions concern a weak limit. We will use only first moments against bounded tests and lower semicontinuity of loss.

To see why the same realization works for the price, start with a countable system of bounded Lipschitz tests containing the normalized mark indicators and spanning a dense subspace of \(L^2(Y,H)\) for every limiting law. One can use compactly supported piecewise linear functions on rational grids for each mark. Include the discrepancies of Lemma~\ref{attrib} for all finite subfamilies and positive rational lower spectral cutoffs in the diagonal selection of Section~\ref{sec:laws}. The fresh head law used in \(J_\psi\) converges to the head marginal there. For any finite subfamily containing the indicators take a maximal subset linearly independent in limiting \(L^2\). Its population Gram, hence \(J_\psi\), is eventually bounded below along the realization. Use the same invertible change of basis throughout this subsequence, chosen so \(\E\psi\psi^\top=I\) under the limiting law. This leaves \(Q_TQ_T^\top\) unchanged. All empirical estimates were applied to fixed tests at fixed cutoffs.

In this basis let \(A_\psi=\E[G\psi^\top]\), \(J_\psi=\alpha I+A_\psi^\top A_\psi\), and \(M=\E[\psi D^\top]\). Pairing with the tail alone gives
\[
 \begin{aligned}
 T^\top C
 &=d^{-1}\sum_j\psi(Y_j,H_j)(W^\top X_j-H_j)^\top\\
 &\longrightarrow \E[\psi(Z-H)^\top]=M+A_\psi^\top L=:P_\psi .
 \end{aligned}
\]
Bounded empirical second moments suffice for this passage. Since the span contains all functions of the mark and \(H\) is independent of \((Y,G)\), we have \(A_\psi\psi=\tau(Y)\) almost surely. Hence \(A_\psi M=\alpha L\) by \eqref{budget}. Thus \(J_\psi M=\alpha P_\psi\). Substituting and using \(T^\top T\to J_\psi\) yields
\begin{equation}\label{budgetidentity}
 J_\psi^{-1}P_\psi=M/\alpha,\qquad
 U_*=\lim U_d=P_\psi^\top J_\psi^{-1}P_\psi
             =L^\top L+M^\top M/\alpha .
\end{equation}

\subsection{Why the two objectives differ}

\paragraph{Frames.}
Condition on \(Y,G,H,N\). The conditional mean of \(D\) is \(f=\E[D\mid Y,H]\), by the joint conditional independence above. Jensen's inequality permits this replacement at no increase in loss. It preserves the loading and decreases the second moment in matrix order. The ridge is constant. The projection of \(f\) onto the finite test span is \(M^\top\psi\). For increasing dense spans, \(M^\top M\) therefore increases in matrix order and converges to \(\E[ff^\top]\). Apply the preceding determinant bound to each span and pass to the limit at the \emph{fixed} matrix \(S\). This gives exactly \eqref{price}. The same report pays one price for the entire field. Under the polynomial row bound there was no head and \(S=I_l\).

\paragraph{Balls.}
Condition instead on \(Y,G,N\). The conditional mean of \(H+D\) is \(\E[D\mid Y]\). Dropping the head also reduces the squared norm charge to \(\tr S\) or leaves it unchanged. Take only \(\psi=b(Y)\) from Section~\ref{sec:intro}, so \(J_\psi=J\), \(A_\psi=A\) and \(P=P_\psi\). Then \(\E[D\mid Y]=M^\top b(Y)\), \(M=P-A^\top L\) and \(L=AJ^{-1}P\). The conditional mean of \(Z\) is \eqref{ball}. To check feasibility put
\[
                     F=J^{-1/2}P S^{\dagger/2}.
\]
By \eqref{budgetidentity}, \(P^\top J^{-1}P=U_*\preceq S\). Hence \(P\) vanishes on the kernel of \(S\), \(P=J^{1/2}FS^{1/2}\), and \(F^\top F=S^{\dagger/2}U_*S^{\dagger/2}\preceq I_l\) obeys the price bound. At zero rate this forces \(F=0\). Removing the remaining independent centered noise by Jensen shows that the zero report is optimal.

In either problem a violation by a fixed margin with probability bounded away from zero would allow the above selection within that event. Nonnegativity and continuity give a limiting lower bound by the loss of \(Z\), including the limiting penalty, contradicting the corresponding infimum. This proves the lower bounds in probability and hence, by nonnegativity, for the limiting expected losses in Theorems~\ref{th:ball} and~\ref{th:fixed}.

%% file: construct.tex
\section{Storing the fit during the scan}\label{sec:construct}

We turn the information price into a storage budget. First fix an accuracy and choose a \emph{finite} table of adjustments to the examples. The matrix cost and the Gaussian variances will be computed for this very table. The learner can therefore reconstruct any part of the adjustment exactly whenever it revisits the same data. At a prescribed finite rate only the running sums will need further rounding.

\subsection{A field for each objective}

Write \(f\) for an adjustment to one example, and define
\[
 L=\alpha^{-1}\E[\tau(Y) f^\top],\qquad
 U=L^\top L+\alpha^{-1}\E[ff^\top],\qquad K=S-U .
\]
Below we have \(U\preceq S\) in each problem. Testing this on the kernel shows that \(f\) lies almost surely in the range of \(S\). Expectations here use the reference experiment with independent head coordinates. A full law may also use an independent uniform variable per example from the tape.

\paragraph{The ball.}
Start with a feasible triple \(S,F,P\) in Theorem~\ref{th:ball}. There is no head. Right multiplication of \(F\) by the range projection of \(S\) preserves \(P\) and decreases \(FF^\top\) in matrix order, so cannot increase the price. With \(L=AJ^{-1}P\), put
\[
 M=P-A^\top L=\alpha J^{-1}P,\qquad f=M^\top b(Y).
\]
Then \(AM=\alpha L\), as required by the definition of \(L\), and
\[
       U=P^\top J^{-1}P=S^{1/2}F^\top FS^{1/2}\preceq S .
\]
Thus adding the Gaussian term with covariance \(S-L^\top L\) to \(f+L^\top G\) gives \eqref{ball}. At \(r=0\) take the zero report as already proved.

\paragraph{Frames and general fitted laws.}
Use the field \(f(Y,H)\) of Theorem~\ref{th:fixed}. For Theorem~\ref{th:laws} instead sample the conditional distribution of \(D\) given \(Y,H\) by a measurable function \(f\) of these variables and the auxiliary uniform. This preserves the full joint law since \(G\perp(H,D)\mid Y\). Under the polynomial row bound the head is absent in both problems.

\paragraph{Choosing the table.}
If \(S=0\), the tail vanishes and only the fixed head approximation below is needed. Otherwise work on \(\mathcal R=\operatorname{range} S\). Multiply \(f\) by a factor slightly below one, which scales \(L\) linearly and \(U\) quadratically. The corresponding change of the score in quadratic mean tends to zero as the factor tends to one. For the ball this amounts to shrinking \(F\). Now \(K\) is positive definite on \(\mathcal R\). At a finite positive rate we have strict slack
\[
           \rho=\tfrac12\log_2
           \frac{\det_{\mathcal R} S}{\det_{\mathcal R} K}<r .
\]
On \(\mathcal R\) one has \(S^{-1/2} K S^{-1/2}=I-S^{-1/2} U S^{-1/2}\). The ratio is therefore the reciprocal of the determinant in \eqref{price}, or that in the ball formula after the range projection. A positive original price decreases strictly and zero already gives slack. At infinite rate only finiteness of \(\rho\) is needed.

Approximate the scaled field in mean square by bounded Lipschitz functions of \(H\) and the possible uniform at each mark, projected onto \(\mathcal R\). Such functions are dense by truncation and continuous approximation on compact sets. Use a finite head with exactly the prescribed covariance on the first \(h\) rows, where \(h\) is fixed. Gaussian heads require at most \(l\) rows. For signs use the truncation and equal small coefficients of Section~\ref{sec:laws}. Couple the two head scores in quadratic distance keeping \((Y,G)\) and the uniform common. For each fixed Lipschitz approximation the field error tends to zero with this distance. When \(S=0\) the fixed head alone now suffices by the head law in Section~\ref{sec:laws}. It can be decoded without storing data.

Finally partition the \(h\) raw head entries per example into finitely many clipping and rounding cells and the possible uniform into intervals. Use one value in \(\mathcal R\) for each cell and mark, taking Gaussian cell boundaries of measure zero and retaining sign patterns exactly. This approximates the bounded field in mean square to arbitrary accuracy. With no head and only the marks one can keep their exact field values. Compute \(L,U,K,\rho\) anew for this table, averaging over the raw head entries as well. The rounded raw coordinates can contain more information than the head score. In the reference law those raw coordinates and the auxiliary uniform are independent of \((G,Y)\), so \(G\perp(H,f)\mid Y\) still holds. Since \(\mathcal R\) is fixed, strict positivity there and any strict slack persist for sufficiently accurate choices. The joint score laws in \eqref{scorelaw} vary continuously in quadratic transport under these approximations, by the same coupling, continuity of square roots and a common \(N\). They give convergence of the population losses by continuity and quadratic growth.

\subsection{An intended output before compression}

Use the finite head coefficients on the first \(h\) rows. In the tail let \(x_{t,j}\) be column \(j\) of \(X_t\), and write \(f\) also for the matrix whose rows are the transposed table values \(f_j\). With \(Z_0\) an independent standard normal array, consider
\begin{equation}\label{target}
        C_*=\frac{X_t f}{\alpha d}+\frac{Z_0 K^{1/2}}{\sqrt n},
        \qquad U_0=\frac{\sqrt n}{\alpha d}X_t f .
\end{equation}
Thus \(U_0\) is the array of means in coordinates scaled by \(\sqrt n\). We need the empirical fitted law for this particular array and an estimate of its energy on the groups we will encode.

\paragraph{Column means.}
Conditionally on \(V\) the columns, including their mark and possible auxiliary uniform, are independent and identically distributed. In Frobenius norm, in probability over \(V\),
\begin{equation}\label{rowmean}
 \mu:=\E[x_{t,j} f_j^\top\mid V]
     = V_t\,\E[G f^\top]+o_P(1)=\alpha V_t L+o_P(1).
\end{equation}
Here \(V_t\) retains the tail rows. The last equality follows from independence of the raw head and auxiliary uniform from the reference pair \((G,Y)\), so \(\E[G f^\top]=\E[\tau(Y) f^\top]\). For Gaussian input condition on the head entries and regress on the remaining score with covariance \(V_t^\top V_t\to I\). Its shift from the head has vanishing second moment. The joint density of the head entries and the full score converges in total variation to the independent product with uniformly bounded second moments. The regression coefficient is \(V_t(V_t^\top V_t)^{-1}\), bounded with high probability. This gives \eqref{rowmean} even for a discontinuous mark.

For signs fix a head pattern. A smooth mark probability \(p\) with bounded first two derivatives gives a tail mean in coordinate \(i\) equal to \(V_i\E p'(G_j)+O(V_i^2)\), with expectation conditional on the teacher and pattern. This follows by differencing the two choices of that sign and replacing the derivative by its value at the full score. The errors vanish in Euclidean norm. The conditional central limit theorem and Gaussian integration by parts give the coefficient \(\E[Gp(G)]\) in the limit. For the noiseless mark approximate its indicator by fixed smooth transitions. Bessel's inequality for the independent tail signs bounds the Euclidean error of all first coefficients by the scalar root mean squared error. This can be made arbitrarily small by the same central limit theorem and then shrinking the transition interval. Sum over the finitely many patterns and marks, averaging the auxiliary uniform if present. The mean calculation only needs bounded fields and applies also to the signed mean in Section~\ref{sec:examples}.

\paragraph{Gram and row estimates.}
In \(U_0^\top U_0/n\) the terms with the same column twice converge to \(\E[ff^\top]/\alpha\) by boundedness, the column norm law and the conditional law of large numbers. Indeed \(\|x_{t,j}\|^2/n\to1\) in mean square and the limiting law of the head entries and mark is the reference product. The terms with distinct columns have conditional mean \((1-1/d)\mu^\top\mu/\alpha^2\) and conditional variance \(O(1/d+n/d^2)\) entrywise. Pairs sharing just one index cost a bounded second moment after integrating out the other two columns, by isotropy and the uniform bound on \(\|\mu\|_{\fro}\) from Bessel's inequality. For two shared indices the squared inner product of two independent columns has expectation \(n-h\), and the fields are bounded. By \eqref{rowmean} this proves
\[
       U_0^\top U_0/n\to U,\qquad
       C_*^\top C_*\to S,\qquad V_t^\top C_*\to L
       \quad\text{in probability}.
\]
The last two assertions use the independent Gaussian array and the conditional law of large numbers for the mean projected onto \(V_t\).

The scaled rows of both the mean and the output have uniformly bounded fourth moments, and their maximum norm is \(O_P(\sqrt{\log d})\). To verify this, the fluctuations of each scaled mean entry about its conditional mean have uniform sub-Gaussian tails by boundedness of \(f_j\), the input tails and conditional independence across examples. For Gaussian input the regression above bounds \(\|\mu_{i,\cdot}\|\) by a constant times \(\|V_{i,\cdot}\|\) on \(V_t^\top V_t\succeq I/2\). The exceptional probability is \(O(n^{-3})\) by the sixth moments on the fixed head. Use the uniform Bessel bound there. On signs the logistic link gives a constant times \(|V_i|\) by differencing. For noiseless signs a mark change upon flipping a tail bit requires the other tail signs to give a sum in an interval of length \(2|V_i|\) at fixed head. Berry--Esseen bounds its probability by
\[
             C\left(|V_i|+\sum_s |V_s|^3\right)
\]
when their variance is at least \(1/2\). With probability \(1-O(n^{-3})\) this holds simultaneously for the tail bits, by the fixed head and the spherical maximum bound. Use \((\sum_s |V_s|^3)^4\le\sum_s |V_s|^6\), whose expectation is \(O(n^{-2})\), and \(\sum_s |V_s|^3\le\max_s |V_s|\). The stated fourth moments and maximum estimate follow in both designs.

\paragraph{A group of any growing size.}
The rows of \(U_0\) are exchangeable before conditioning on \(V\). Permuting the tail features and the corresponding teacher rows together leaves all field entries fixed. Thus for a prescribed group \(I\) of \(m\to\infty\) tail coordinates,
\[
        m^{-1}(U_0)_I^\top (U_0)_I\ \longrightarrow\ U
        \quad\text{in probability}.
\]
Indeed the mean squared Frobenius difference from the whole tail average is the same as for a simple random sample without replacement. For rows \(z_i^\top\) the latter difference, averaged conditionally over the sample, is bounded by
\(m^{-1}(n-h)^{-1}\sum_i\|z_i\|^4\)
by the finite population variance formula. Take expectations and use the fourth moment bound. In particular no positive lower bound on the group fraction is needed.

\paragraph{Fitted scores.}
Remove one or two specified examples from the sum in \eqref{target}, keeping the original denominator. The Gram and loading limits and vanishing maximum unscaled row still hold, since each removed term has norm \(O_P(d^{-1/2})\). Given the remaining data, teacher and Gaussian array, the omitted tail projections and scores converge jointly to independent copies of a Gaussian pair with score covariance \(I\), projection covariance \(S\) and cross covariance \(L\). Indeed the head has vanishing teacher mass and the tail projections are Gaussian or satisfy Lindeberg by the maximum row bounds. The limiting pair is independent of the raw head and the auxiliary uniform. Apply the channel and table to the omitted examples, using the null limiting boundaries of the sign and Gaussian cells.

Restoring example \(j\) adds \(\|x_{t,j}\|^2 f_j/(\alpha d)=f_j+o_P(1)\) to its own projection. The contribution to the other example vanishes in mean square by boundedness and the inner product estimate above. The two tests with one and two omitted examples give convergence of the empirical law in probability by the second moment method. Including the head, the fitted limit is
\[
                 H+f+L^\top G+(S-L^\top L)^{1/2}N .
\]
For quadratic distance the fourth moments of a single fitted value are bounded. In the one-example deletion the remaining coefficient norm has bounded fourth moment by bounded fields, the operator moments and Gaussian noise. The omitted projection has conditional fourth moment controlled by that norm to the fourth power, and the self term has bounded fourth moment by the column norm moments. Truncating squares now gives the claimed quadratic convergence jointly with score and mark.

\subsection{From an approximate tail to a valid report}

For fixed parameters it suffices to approach \(C_*\) in Frobenius norm in a coupling, to arbitrarily small tolerance. We explain the final decoding once. Use range coordinates on \(\mathcal R\), fill any kernel coordinates with zeros, and correct the approximate tail \(\widehat C\) by
\[
                \widehat C(\widehat C^\top\widehat C)^{-1/2} S^{1/2}
                         \quad\text{on }\mathcal R .
\]
Near \(S\) the multiplier is bounded and tends to the identity as the Gram approaches \(S\). This correction uses only the stored indices and public information. With the fixed head it enforces the original constraint exactly. If decoding fails, the Gram is singular on \(\mathcal R\) or the corrected rows violate a required cap, use the zero report for balls or a fixed orthonormal frame, for example real cosine columns with row norms \(O(n^{-1/2})\). A bound \(O(d^{-a'})\) on rows before correction for \(a<a'<1/2\) suffices for the required \(d^{-a}\) bound.

We need one fixed radius that works with probability tending to one. Apply the following estimate to the raw design \(X\), before conditioning on marks or choosing any fields. For fixed unit vectors \(u,v\),
\(\E\exp(tu^\top Xv)\le\exp(t^2/2)\)
by independence, the Gaussian identity or \(\cosh x\le\exp(x^2/2)\), and \(\sum_{ij}u_i^2v_j^2=1\). On each unit sphere a maximal \(1/4\)-separated set is a \(1/4\)-net. Packing disjoint open balls of radius \(1/8\) inside the ball of radius \(9/8\) bounds the net sizes by \(9^n\) and \(9^d\). Approximating the two arguments in turn loses at most \(\|X\|_{\op}/2\). The two-sided exponential bound and a union bound give
\[
  \Prob\{\|X\|_{\op}>M\sqrt d\}
       \le 2\cdot 9^{n+d}\exp(-M^2d/8)\le e^{-c d}
\]
for fixed sufficiently large \(M\), some \(c>0\) and all large \(d\), since \(n/d\to\alpha\). On the complementary event every row and column restriction obeys the same norm bound.

For a coefficient perturbation \(\Delta\) the empirical root mean square change in the fits is \(\|X^\top\Delta\|_{\fro}/\sqrt d\), at most \(M\|\Delta\|_{\fro}\) on this event. Pairing the fits example by example thus transfers a sufficiently small fixed coefficient tolerance to any prescribed quadratic transport tolerance. Vanishing errors preserve the limits above. The empirical losses including the ridge are bounded by a fixed multiple of \(1+\|X\|_{\op}^2/d\), since both the report and teacher are bounded in Frobenius norm. Operator moments give uniform integrability.

\paragraph{Linear storage at fixed accuracy.}
First suppose the constant multiplying \(n\) in the storage allowance can be chosen for each tolerance. Store the finite symbols for all examples from the leading head rows. At each subsequent row compute that row of \(\sqrt n\,C_*\), including its independent public noise. Round in range coordinates to a fixed fine mesh and store the prefix in a lattice ball of radius \(C_0\sqrt n\). A large fixed \(C_0\) suffices with high probability by the Gram limit, also for prefixes. Disjoint mesh cubes and the volume of the enlarged ball give \(O_\epsilon(n)\) bits for any prescribed Frobenius tolerance \(\epsilon\) after scaling back. Overflow uses a default. In the diffuse case the maximum scaled row bound survives rounding. This proves one-sweep attainment in Theorem~\ref{th:laws} at each fixed tolerance and covers the ball when \(r=\infty\).

\subsection{Coding at a prescribed positive finite rate}

Take \(\rho<R_1<R_2<r\). Use orthonormal coordinates throughout on the fixed space \(\mathcal R\), including when rounding. We show how to spend \(mR_2+O(1)\) output bits for a group of \(m\) rows. We will budget the workspace separately. Use the public proposal law of independent \(N(0,S)\) rows. The target law for the group has independent \(N(z_i,K)\) rows, with \(z_i^\top\) the computed scaled means. Write \(p_0,q_0\) for target and proposal densities and \(U_m=m^{-1}\sum_i z_i z_i^\top\). Under the target the log density ratio in bits per row has expectation
\[
      \frac1m\E_{p_0}\log_2(p_0/q_0)
       =\rho+\frac{\tr(S^{-1}(U_m-U))}{2\log 2}.
\]
This follows by integrating the two Gaussian quadratic forms and using \(K+U=S\). The variance of the normalized log ratio is \(O((1+\tr U_m)/m)\) by summing the variances of independent quadratic and linear Gaussian terms. Test that \(U_m\) lies in a fixed small neighborhood of \(U\) on which the expectation is strictly below \(R_1\) by a fixed amount. Otherwise use a default.

On passing this test, the region \(p_0/q_0\le2^{mR_1}\) has target mass \(1-o(1)\) uniformly. We may also require the proposed group norm to be at most \(C_1\sqrt m\). For sufficiently large fixed \(C_1\) this retains the same conclusion by concentration of the squared norm under the target, with variance \(O(m)\). Draw \(\lfloor2^{mR_2}\rfloor\) independent proposals with independent uniforms from a separate part of the public tape for each group. Accept the first in this region whose uniform is at most \(2^{-mR_1}p_0/q_0\), recording the index or a default for failure. The success probability per trial is \(2^{-mR_1}\) times the retained mass. Conditional on success the law is exactly the restricted target after averaging over the proposals and uniforms. In particular the decoded group can be coupled to the target with probability of discrepancy tending to zero. All conditioning here fixes the means before the public lists are drawn. No information about the means has to be retained by the decoder.

\paragraph{Workspace when there is a head.}
Reserve the indices for every group. At least \(\delta n\) bits remain for some \(\delta>0\) for large \(n\). Split the examples into a fixed number \(q\) of pieces so that the head symbols and table entries for one piece fit in less than a third of that slack. Next split the tail features into \(g\) consecutive groups of nearly equal sizes. For one group use \(q\) sweeps in forward order. In sweep \(s\) recover the symbols of piece \(s\) from the leading head visits, then add its contribution to the scaled means of that group's rows as they arrive. The table entries are represented by their finite indices. Only the original marks, tape and current row are needed in addition to the state.

Round each update in range coordinates to mesh \(\eta/q\). Let \(M_f\) bound the row norms of the fixed table. On the same raw design event, for any tail rows \(I\) and example set \(J\),
\[
 \left\|\frac{\sqrt n}{\alpha d}X_{I,J}f_J\right\|_{\fro}
 \le \frac{\sqrt n}{\alpha d}\,M\sqrt d\, M_f\sqrt d
 =\frac{M M_f}{\alpha}\sqrt n .
\]
This holds simultaneously for every group and every prefix of pieces, even though the field depends on the data. During a sweep split the group into updated and pending rows, using the new and old prefixes respectively. The bound also covers any partial piece for the row in hand. At most \(q\) roundings per row add \(O(\eta)\) per row, hence \(O(\eta\sqrt n)\) in Frobenius norm. Thus one fixed lattice radius \(C_2\sqrt n\) suffices throughout, independently of the group count. For a group of size \(m\) the buffer costs at most
\[
          O\!\left(m\log\!\left(2+C_3\sqrt{n/m}\,q/\eta\right)\right)
                    \quad\text{bits}
\]
by the same volume comparison. Choose \(\eta\) small and then \(g\) sufficiently large but fixed. This cost is then less than another third of the slack. The remaining bits cover flags and positions. Overflow invokes the default. At the final relevant visit encode the group and release its buffer. Transition computation is unrestricted. This uses \(gq\) sweeps and never stores all the means at once.

For each of these finitely many groups the \emph{unrounded} mean Gram per row converges to \(U\) by exchangeability. Each rounded mean Gram differs by at most \(O(\eta)\) on this event by Cauchy--Schwarz, with a constant independent of the chosen fixed \(g\). Thus \(\eta\) can be chosen before \(g\) to pass the test with probability tending to one. Couple all groups to the targets at their computed means. Translate to the exact means with the same Gaussian noise. After division by \(\sqrt n\) the resulting Frobenius error is \(O(\eta)\) with high probability. This gives arbitrary accuracy with a fixed number of sweeps per tolerance.

\paragraph{One sweep without a head.}
In the ball and polynomially restricted frame problems the entire field is known from the marks. Use consecutive groups of \(m=\lfloor\sqrt n\rfloor\) rows. Compute their scaled means as the rows arrive, rounding to inverse polynomial mesh within polynomial range. The buffer and all index overhead cost \(O(\sqrt n\log n)=o(n)\) bits in addition to the at most \(nR_2\) bits for the nominal rates. The row estimates ensure vanishing overflow probability. Encode each full group at its last row, before the buffer is reused. Use a zero block for each failed group and for the last incomplete group.

When a row cap is required, also restrict accepted proposals to rows of norm at most \(d^{1/2-a'}\) in scaled coordinates. For a uniformly chosen full group the mean test passes with probability tending to one by the group estimate. The additional cutoff loses vanishing target mass on average by the maximum scaled row estimate for \(\sqrt n\,C_*\) and the vanishing rounding error. Hence the probability of failed coupling in this random group tends to zero. To see this, on retained mass at least \(1/2\) the probability of exhausting the list is at most \(\exp(-2^{m(R_2-R_1)}/4)\) for large \(m\). The probability of smaller mass tends to zero.

It suffices to control the average error over the groups. Couple conditionally with independent target noises across groups. The decoded squared norm per scaled row averaged over a group is at most \(C_1^2\). On the target side use the original means with the same Gaussian noise. The corresponding average has bounded second moment by the row fourth moments. Thus Cauchy--Schwarz bounds the expected contribution from failed couplings by a quantity tending to zero. The same is true of the ignored remainder by its fraction of rows. Translating back from the rounded means costs a vanishing amount. After scaling by \(1/\sqrt n\), the overall Frobenius error therefore vanishes in probability, even though simultaneous success of all groups was never needed.

Finally, take successively finer fixed approximations, choosing the dimension thresholds so that the storage, pass and accuracy requirements hold at each step. Any diverging allowance of sweeps in Theorem~\ref{th:fixed} eventually covers each fixed count. In the other cases one sweep suffices. Applying the decoding correction and the loss bound above to a sequence approaching the respective infimum proves attainment in Theorems~\ref{th:ball} and~\ref{th:fixed}. The same choice for a fixed target law at growing rate proves the asserted convergence in Theorem~\ref{th:laws}.

%% file: examples.tex
\section{Changing the order of the same observations}\label{sec:examples}

\begin{proof}[Proof of Theorem~\ref{th:contrast}]
Sections~\ref{sec:transition} and~\ref{sec:cubedge} establish \eqref{eq:critical}. They imply the example-order limit throughout \eqref{product}, since the terminal count alone gives vanishing advantage also for smaller \(B\). For this last assertion use the cap estimate and the replica argument, which have no lower bound on \(B\). The feature-order limit follows from Theorem~\ref{th:fresh} and the normal sign formula. It remains to prove the larger-scale assertion on the cost of a strict improvement.

\input{gain}

\paragraph{Improving even over the infinite-rate value in both orders.}
Split the examples deterministically into two parts of sizes \(d_i\sim d/2\), with design submatrices \(X^{(i)}\) and label vectors \(y^{(i)}\). Put
\[
 a_i=X^{(i)}y^{(i)}/d_i,\quad a=Xy/d,\quad
             g=(X^{(2)}(X^{(2)})^\top/d_2-I)a_1 .
\]
With \(c=\sqrt{2/\pi}\) we have \(\mu=\E[xY\mid v]=cv+o_P(1)\) in norm as in \eqref{rowmean}, \(v^\top a\to c,\ \|a\|^2\to c^2+\alpha,\ \mu^\top a_1\to c^2\). These follow from the same one-index and two-index moments as in \eqref{target}.

Condition on \(v\) and the first half, with \(\|a_1\|\) bounded. By fourth moments \(v^\top g,a_1^\top g\to0\), but \(a_2^\top g-(n/d_2)c^2\to0\). Indeed the diagonal in the double sum before subtraction is \((n/d_2)a_2^\top a_1+o_P(1)\), exactly so on the cube and by norm concentration on Gaussian input. The off-diagonal kernel \(y_i(x_i^\top x_j)(x_j^\top a_1)\) has expectation \(\mu^\top a_1\). Its one-index projections \(y_i x_i^\top a_1\) and \((\mu^\top x_j)(x_j^\top a_1)\) have bounded second moments. Its own second moment is \(O(n)\) by conditioning on \(j\) and using fourth moments. Hence the off-diagonal average has variance \(O(1/d+n/d^2)\), and its mean cancels the subtraction up to vanishing error.

It follows that \(a^\top g\to\alpha c^2>0\). With high probability \(\|g\|\) is bounded by a fixed constant, by the operator bound. For sufficiently small fixed \(\lambda>0\), normalizing \(a-\lambda g\) gives cosine exceeding \(c/\sqrt{c^2+\alpha}\) by a fixed amount with probability tending to one. For signs both \(a\) and \(g\) have vanishing largest entry by the bound on \(\mu\), conditional scalar tails and a union bound. Hence the fresh sign error strictly improves in both designs.

\paragraph{Peak storage.}
Use a fixed number of products with \(X^{(i)}/\sqrt{d_i}\) or its transpose and bounded-norm vectors. Store each completed vector on a fixed-radius lattice ball with mesh \(\epsilon/\sqrt d\) and overflow fallback, costing \(O_\epsilon(d)\) bits by volume. In the orientation where an output coordinate requires accumulation through arrivals, compute groups of \(\Theta(B/\log d)\) coordinates at a time, capped at the vector length. Polynomial ranges and inverse-polynomial arithmetic suffice for these running sums. Indeed on the operator event even partial products have bounded norm for bounded input norm, and a mesh \(d^{-3}\) per update costs vanishing error over \(O(d)\) updates in \(O(d)\) coordinates. In the other orientation each coordinate can be completed at its visit. For sufficiently large \(B/d\) these buffers and completed vectors fit, using \(O(1+d\log d/B)\) passes. Operator bounds propagate fixed errors through these finitely many products and normalization is stable at the indicated nonzero overlap. An error of norm \(\epsilon\) in a unit predictor changes its fresh projection by at most \(\epsilon\) in root mean square by isotropy. A margin split at a small fixed threshold therefore retains a strict gain, even if rounding errors are concentrated. Conversely any subsequence with \(pB/(d\log d)\to0\) is ruled out by the two risk bounds, taking a further rate subsequence as necessary. This proves the claimed order.
\end{proof}

%% file: gain.tex
\paragraph{A gain at every positive product ratio in feature order.}
The idea is to alter the signed empirical mean only on the middle third of the features. The first third supplies the information for the correction. The last third allows us to reclaim the working storage in time to finish the report. In particular we need no extra pass for output.

Split the feature indices into consecutive thirds \(I,J,K\), rounded to integer sizes, and write \(P_I,P_J\) for their coordinate projections in \(\R^n\). Fix in advance a set \(S\) of \(m=\lfloor\rho d\rfloor\) examples, \(0<\rho<1/2\), and let \(A\) be its complement. Use the label vector \(y\) and form
\[
 a=Xy/d,\quad u=P_I X_A y_A/|A|,\quad
 t_j=X_j^\top u\quad(j\in S),\quad
 g=P_J X_S\widetilde t/d,\quad w=a-\eta g .
\]
Independently round each \(t_j\) to one of its two adjacent integers, preserving its conditional mean. The resulting \(\widetilde t_j\) differ from the scores by at most one. First consider exact arithmetic. We claim, with \(c=\sqrt{2/\pi}\), that in probability
\begin{equation}\label{eq:third}
 \begin{gathered}
 v^\top a\to c,\qquad \|a\|^2\to c^2+\alpha,\qquad
 v^\top g\to0,\qquad a^\top g\to\rho\alpha c^2/9,\\
 \Prob\{\|g\|^2\le C_\alpha\rho\}\to1 .
 \end{gathered}
\end{equation}
Indeed \(\mu=\E[xY\mid v]=cv+o_P(1)\) in norm by \eqref{rowmean}. Conditional on \(v\), the independent signed columns have second moment matrix \(I_n\) and bounded directional fourth moments. Separating equal and distinct indices in the squared norm of the average of the centered columns gives variance \(O(n^2/d^3+n/d^2)\). This proves the first two limits. Likewise \(\|u\|\) is bounded with high probability by a constant independent of \(\rho\), and \(\mu^\top u\to c^2/3\) since \(\|P_Iv\|^2\to1/3\).

Condition on \(v\) and the observations in \(A\), with \(\|u\|\) bounded. The rounded scores have uniformly bounded fourth moments, so \(\sum_{j\in S}\widetilde t_j^2\le C m\) with high probability. We do not condition on the labels on \(S\). Although available to the learner, they are unused in this score calculation, so the rounded scores are independent of the middle-third entries on \(S\). The operator norm bound gives the assertion on \(\|g\|\), and conditional variance gives \(v^\top g\to0\) and \((X_Ay_A/d)^\top g\to0\). Scalar concentration and a union bound give \(\|g\|_\infty=o_P(1)\), as also for \(a\) using the estimate on \(\mu\).

The remaining part of \(a^\top g\) is
\[
             d^{-2}\sum_{i,j\in S}Y_i (X_i^\top P_J X_j)\widetilde t_j .
\]
By uniform concentration of the column norms on \(J\) and the score bound, the diagonal is \((|J|/d^2)\sum_{i\in S}Y_i\widetilde t_i+o_P(1)\). Its limit is \(\rho\alpha c^2/9\), since the conditional expectation of each summand in this last sum is \(\mu^\top u\). To check the remaining terms put \(b_i=P_J X_iY_i\), \(b=P_J\mu\) and \(h_i=P_J X_i\widetilde t_i\). Before normalization their sum is
\[
      (m-1)\sum_{j\in S}b^\top h_j+
                 \sum_{\substack{i,j\in S\\i\ne j}}(b_i-b)^\top h_j .
\]
Here \(\E h_i=0\) and \(\E h_i h_i^\top=\E[\widetilde t_i^2]P_J\) under our conditioning. The first sum including its multiplier has variance \(O(m^3)\). In the second only identical and reversed ordered pairs contribute to the second moment, each at most \(O(n)\) by the second-moment matrices and Cauchy--Schwarz. Thus the variance after normalization is \(O(1/d+n/d^2)\). This proves \eqref{eq:third}. Choose \(\eta>0\) and \(0<c'_\alpha<2\eta\alpha c^2/9-\eta^2 C_\alpha\), independently of \(\rho\). Then \(v^\top w\to c\) and with high probability
\[
                    \|w\|^2\le c^2+\alpha-c'_\alpha\rho
\]
giving a cosine gain at least \(k_\alpha\rho-o_P(1)\) for \(k_\alpha=cc'_\alpha/(2(c^2+\alpha)^{3/2})\).

\paragraph{Paying for the correction and the report together.}
Fix \(r_0>0\) with \(B\ge r_0 n\) eventually and take \(\rho=c_0\min\{1,\lambda\}\). Split \(S\) into groups of size at most \(\lfloor B/(C_1\log(2d))\rfloor\), filling all but the last. For large \(C_1\) and then small \(c_0>0\) depending only on \(r_0,\alpha\) these fit in \(p\) passes, since the total capacity is eventually at least \(\lambda d/(4C_1)\). We may take \(c_0<1/(4C_1)\). In the first third of each used pass compute \(u_i\) at each visit and accumulate the corresponding terms in the group's scores. Polynomial cutoffs and mesh \(d^{-6}\) for the partial sums cost at most \(B/10\) bits. On the event of polynomial data bounds choose cutoffs large enough to avoid clipping. The error per score is \(O(nd^{-6})\), so common uniform coins couple all roundings to the exact ones with failure probability \(O(mnd^{-6})=o(1)\) on this event.

Keep the completed integers, extended by zeros, as one index in the lattice ball of radius \(C\sqrt m\) in \(\R^m\). The disjoint unit cubes give a cost of \(C_2m+O(1)\) bits, at most \(B/10\) on decreasing \(c_0\). A large fixed \(C\) makes overflow negligible by the score bound, since the partially filled vector never exceeds the completed vector in norm. The schedule determines the completed indices. At a group boundary the unrestricted transition replaces the old packed index by the new one. In the last used pass also form each \(a_i\) on arrival. All scores are ready when \(J\) starts, so compute the required \(w_i\) at each visit and discard the score index at the end of \(J\).

Divide each third into balanced blocks of lengths asymptotic to \(\sqrt n\), distributing the remainder across the blocks. For all sufficiently large \(n\) set
\[
 s_n=\min\left\{\lfloor\log_2 n\rfloor,
                          (B-\lceil n^{3/4}\rceil)/n\right\}.
\]
Thus \(s_n\to r\), also when \(r=\infty\). In the last pass use for each block of length \(b\) a fresh public book of \(2^{\lfloor s_nb\rfloor}\) independent uniform unit vectors. Store a nearest direction and the block norm rounded to mesh \(n^{-3}\). Approximate the entries in the unfinished block at the same mesh, with polynomial cutoffs. The norms, unfinished block, flags and counters together cost \(O(\sqrt n\log n)\) bits. Through the end of \(J\) the simultaneous cost for the completed directions and both score stores is at most \(2s_n n/3+B/10+B/10+O(\log n)\le13B/15+O(\log n)\), leaving room for this overhead. Thereafter \(s_n n\le B-\lceil n^{3/4}\rceil\) suffices for the directions. Use a fixed default on failure. A single finished flag can disable updates on all unused sweeps. We need to count only the groups, of which there are at most \(d\).

Condition on the teacher and all randomness before the codebooks, including the mesh-rounded inputs to the books. Their total Euclidean perturbation is \(o(1)\). The cosine in every nonzero block tends uniformly in probability to \(q_r=\sqrt{1-2^{-2r}}\) by the spherical cap estimate, with exponentially small tails in \(b\) at fixed tolerance. For \(r=\infty\), only the lower tail at fixed thresholds below one is needed. The independent residual directions are uniform in the respective perpendicular spaces. Writing \(\widehat r_D\) for the stored norm on block \(D\), their total contribution against \(v\) has conditional variance bounded by
\[
      \sum_D \widehat r_D^2\|P_Dv\|^2/(|D|-1)=O_P(n^{-1/2}),
\]
since the block lengths are balanced and the sum of squared norms is bounded in probability. The rounding errors have vanishing total norm. Thus the reconstructed norm is \(\|w\|+o_P(1)\), and its pairing with \(v\) is \(q_r v^\top w+o_P(1)\). Its largest coordinate vanishes by diffuseness of \(w\) and a union bound on the residual spherical coordinates.

Use the sign of the reconstructed predictor. The normal angle formula applies exactly on Gaussian input and up to \(o(1)\) on binary input by the conditional triangular-array central limit theorem, since both normalized marginals have continuous limits. The cosine gain over the value inside the arccosine in \eqref{signrisk} is at least \(q_r k_\alpha\rho-o_P(1)\). Since the derivative magnitude of arccosine is at least one and the errors are bounded, \(c_{\alpha,r}=q_r k_\alpha c_0/(2\pi)\) suffices in expectation. The constants are independent of \(\lambda\), while convergence is for each fixed positive \(\lambda\). Conversely a zero lower limit gives a subsequence satisfying \eqref{product}, on which \eqref{signrisk} is optimal.

%% file: references.tex
\paragraph{Verification and provenance.}
The \href{https://github.com/joshnunley/feature-order-learning/tree/v1.0.0}{verification companion, version 1.0.0} contains seven Lean proofs of finite algebraic implications and three exact examples. These concern the cut argument, the price identity and the correction of a signed mean. The proofs of the probabilistic premises, the storage bounds and the asymptotic results are in this article. Joshua Nunley directed the research. OpenAI's Codex was used extensively in developing the mathematics, preparing the manuscript and checking arguments and sources. A technical review identified a failure of a preliminary row deletion argument and suggested grouping rows on logarithmic scales. This led to the grouped projections used here, retaining the entire orthogonal complement. A further review identified the small-dimension gap in rounding the number of accumulated coordinates and suggested the one-bit Gaussian construction. A separate AI review of the training proofs identified the need to justify a fixed buffer radius and suggested the sphere-net estimate in Section~\ref{sec:construct}.